\documentclass[11pt,a4paper]{amsart}
\usepackage[margin=2.6cm]{geometry}
\usepackage{amsmath,amssymb,mathtools,enumitem,booktabs}
\usepackage{tikz}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[expansion=false]{microtype}
\definecolor{ink}{RGB}{22,52,85}
\definecolor{teal}{RGB}{0,102,94}
\definecolor{clay}{RGB}{159,63,25}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=teal,urlcolor=ink]{hyperref}
\hypersetup{pdftitle={Gaussian sensitivity and critical rearrangements in random assignment},
 pdfauthor={Jack Kenter},pdfsubject={Probability and combinatorial optimization}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\R}{\mathbb R}

\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}

\newcommand{\one}{\mathbf{1}}
\newcommand{\eps}{\varepsilon}

\title[Gaussian sensitivity in random assignment]{Gaussian sensitivity and critical rearrangements\\ in random assignment}
\author{Jack Kenter}
\thanks{Independent researcher. Contact: \href{mailto:jackkenter.research@gmail.com}{\texttt{jackkenter.research@gmail.com}}.}
\date{22 December 2026. Preprint, not peer-reviewed.}
\begin{document}
\raggedbottom
\begin{abstract}
How many partners change when every entry of a random cost matrix
is perturbed? For an $n$ by $n$ matrix of independent rate-one exponential
costs, add independent centered Gaussian errors of standard deviation
$\eta$. Throughout $n^{-7/4}\ll\eta\ll n^{-1}$ the changed fraction is
asymptotic to $c_{\rm G}(n\eta)^{2/3}$, where
$c_{\rm G}=0.4434308507\ldots$ is an integral of a classical diffusion
flame profile. For one noise direction the relative error tends to zero
uniformly on moving intervals, in probability and in every finite
$L^p$. At $\eta=yn^{-7/4}$ the rescaled costs and mutual distances
of successive winners converge on compact $y$-intervals. Their
limit comes from an envelope of lines on a Brownian continuum
random tree with one shared Gaussian noise. Recentering at any
deterministic $y$ preserves the joint law of relative costs, slopes
and mutual distances. The switches are stationary but not Poisson:
we compute the first two terms of the probability of at least one
switch in a short interval. Below this scale a change is rare, but
when it occurs it still involves order $\sqrt n$ rows.
\end{abstract}
\maketitle
\tableofcontents

\section{When does the cheapest assignment change?}\label{sec:intro}

A cost estimate changes a little. The cheapest assignment may not
change at all. If it does, one alternating cycle can give many rows
new partners. How large is the error that first makes this likely?
Once many alternatives are competitive, how accurately can we predict
the number of rows that change?

\subsection{One matrix, one direction}
Let $Y$ have independent rate-one exponential entries and $G$ independent
standard normal entries, independently of $Y$. Identify a permutation
of $[n]$, $n\ge2$, with its incidence matrix. For a cost array $A$ write
\[
 C(A)=\min_\pi\langle A,\pi\rangle,\qquad
 \langle A,\pi\rangle=\sum_i A_{i,\pi(i)},\qquad
 d(\pi,\tau)=n^{-1}\#\{i:\pi(i)\ne\tau(i)\}.
\]
For $W_\eta=Y+\eta G$ let $\sigma_\eta$ be a minimizer and
$\sigma=\sigma_0$. The minimizer is unique almost surely at each
fixed amplitude. We keep $G$ fixed as $\eta$ varies. Put
\[
 m_\pi=nd_\pi=nd(\pi,\sigma),\qquad
 R_\pi=\langle Y,\pi\rangle-C(Y),\qquad
 M_\eta=\langle W_\eta,\sigma\rangle-C(W_\eta).
\]
These are counts and \emph{total} costs. The regret $R_{\sigma_\eta}$
is measured on the original matrix; the saving $M_\eta$ is measured
on the perturbed matrix. The identity
\begin{equation}\label{eq:lines}
 M_\eta=\max_\pi\{\eta\langle G,\sigma-\pi\rangle-R_\pi\}
\end{equation}
separates the two sources of randomness. Each competitor offers
a line with an entry cost and a random slope. The winning slope is
nondecreasing. The number of changed partners need not be.

\begin{figure}[ht]
\centering
\begin{minipage}[c]{.40\linewidth}
\centering\small
$W_\eta$ minus a common $1$\\[4pt]
$\begin{pmatrix}
0 & 1/4-\eta & 20\\
11/4-\eta & 0 & 1/4\\
1/2&20&0
\end{pmatrix}$
\end{minipage}\hfill
\begin{minipage}[c]{.58\linewidth}
\centering
\begin{tikzpicture}[x=2.10cm,y=.67cm,font=\footnotesize]
\draw[gray!60,->] (0,-.78)--(0,3.36) node[above,ink]{score};
\draw[gray!65,->] (0,0)--(3.36,0) node[right,ink]{$\eta$};
\draw[gray!65,densely dashed] (1,-.13)--(1,2.73) (2,-.13)--(2,2.73);
\draw[teal!65,dashed] (.4,-.6)--(1,0) (2,1)--(3.05,2.05);
\draw[clay!70,dashed] (1.2,-.60)--(2,1);
\draw[ink,very thick] (0,0)--(1,0);
\draw[teal,very thick] (1,0)--(2,1);
\draw[clay,very thick] (2,1)--(3.03,3.06);
\fill[ink] (1,0) circle (1.6pt) (2,1) circle (1.6pt);
\node[below] at (1,-.1) {$1$};
\node[below] at (2,-.1) {$2$};
\node[teal,above left,inner sep=2pt] at (1.64,.64) {$\eta-1$};
\node[clay,above left,inner sep=2pt] at (2.83,2.66) {$2\eta-3$};
\node[ink] at (.50,-1.3) {0 rows};
\node[teal] at (1.5,-1.3) {3 rows};
\node[clay] at (2.57,-1.3) {2 rows};
\end{tikzpicture}
\end{minipage}
\caption{A decrease in displacement. The identity wins first,
then $(123)$, then $(12)$. The two alternatives share the entry
$(1,2)$. Replacing the illustrated direction by one shared array of
independent standard normals gives their slopes covariance three:
this entry and the two old diagonal entries they both drop.}\label{fig:lines}
\end{figure}

\subsection{The three regimes}
Use two measures of noise,
\[
 t=n\eta,\qquad y=n^{7/4}\eta .
\]
The first compares the error with the order of a typical selected
entry. The second compares it with the gap between competing assignments.
For a fixed competitor given $Y$, the standard deviation of its noise
reward is $\eta\sqrt{2m_\pi}$. A typical low-cost rearrangement in
the square-root regime of \cite[\S12]{PaperI} moves order $\sqrt n$
rows at cost of order $n^{-3/2}$. Equating the two scales suggests
$\eta\asymp n^{-7/4}$. This calculation says nothing about an
optimum chosen \emph{after} seeing the noise.

\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Amplitude & Probability of change & Rows changed, given change\\
\midrule
$0<y\to0$ & $\sim\alpha y$ & random on scale $\sqrt n$\\
$y\to y_0\in(0,\infty)$ & $\to 1-p(y_0)$ & random on scale $\sqrt n$\\
$y\to\infty,\ t\to0$ & $\to1$ & $\sim c_{\rm G}\,n t^{2/3}$\\
\bottomrule
\end{tabular}
\end{center}
Here and below $\ll$ denotes little-oh. The last row holds on an
entire interval at once. To specify its constant, set $H=-M'$ for
the nonnegative solution on the half-line of
\begin{equation}\label{eq:front}
 M''=\tfrac23 M(z)(z+M(z)),\qquad M'(0)=-\tfrac12,\qquad
 M(+\infty)=0 .
\end{equation}
The function $M$ without a subscript is a deterministic profile,
distinct from the saving $M_\eta$. Appendix~\ref{sec:front} gives
uniqueness and the numerical enclosure
\begin{equation}\label{eq:constant}
 c_{\rm G}:=\int_0^\infty H(z)(1-H(z))\,dz
 \ \in [0.443430850719555556,\,0.443430850719555557].
\end{equation}

\begin{samepage}
\begin{theorem}[Uniform response]\label{thm:window}
Let $n^{-7/4}\ll\eta_-\le\eta_+\ll n^{-1}$ be deterministic.
With $t=n\eta$, put
\[
 \Delta_n=\sup_{\eta_-\le\eta\le\eta_+}\,
 \sup_{\pi:\langle W_\eta,\pi\rangle=C(W_\eta)}
 \left(\left|\frac{d_\pi}{t^{2/3}}-c_{\rm G}\right|
 +\left|\frac{R_\pi}{t^2}-\frac14\right|
 +\left|\frac{M_\eta}{t^2}-\frac14\right|\right).
\]
Then $\Delta_n\to0$ in probability and in $L^p$ for every fixed
$1\le p<\infty$. For every $\delta>0$ there exists $c_\delta>0$
such that with probability tending to one over $Y$,
\[
 \PP_G\{\Delta_n>\delta\mid Y\}
 \le \exp\{-c_\delta n(n\eta_-)^{4/3}\}.
\]
\end{theorem}
\end{samepage}

The conditional estimate gives no such exponential rate for exceptional
cost matrices. The supremum includes both choices at a switch.
For example, a doubling of noise in this regime multiplies the
number of changed rows by $2^{2/3}$ to first order and the regret
by four. The fraction changed nevertheless vanishes.

\subsection{What replaces a deterministic equivalent at the boundary?}
At $\eta=yn^{-7/4}$ multiply the number of changed rows by $n^{-1/2}$
and both costs by $n^{3/2}$. The limit of \eqref{eq:lines} is again an
envelope. A competitor $\gamma$ on a Brownian continuum random tree
(CRT) has a cost $Z_\gamma$ and occupies a union of paths $A_\gamma$.
Draw \emph{one} white noise $W$ on tree length $\ell$ and use the lines
\[
 y\sqrt2\, W(A_\gamma)-Z_\gamma ,
\]
including the zero line. The maximizing path length, cost and score
are denoted by $X(y),Z(y),F(y)$. Length in the intersection of two
competitors contributes noise to both. Independent draws for different
competitors would already give the wrong covariance in
Figure~\ref{fig:lines}.

The following summary is made precise in
Theorems~\ref{thm:critical}, \ref{thm:stationary}, \ref{thm:rare},
\ref{thm:switches} and~\ref{thm:persistence}.
\begin{itemize}[leftmargin=1.6em]
\item \emph{Critical path.} The scaled triple converges jointly on
compact amplitude intervals to $(X,Z,F)$, with the switch times
and the pairwise distances between all winners. The conditional
law over $G$, viewed as a random measure as $Y$ varies, also
converges in distribution.
\item \emph{Stationarity.} Move the origin to any deterministic
amplitude and measure costs and slopes relative to the winner there.
Even the list of losing alternatives, with all mutual distances,
has its original law. The switch times form a stationary point
process of intensity
$\alpha=\Gamma(3/4)(3/2)^{3/4}/(3\sqrt\pi)=0.31236\ldots$.
\item \emph{Dependence.} The probability $p(y)=\PP\{X(y)=0\}$ of no
switch between zero and $y>0$ lies strictly between zero and one.
As $y\downarrow0$,
\[
 p(y)=1-\alpha y+\frac{11}{96}\sqrt{\frac{\pi}{24}}\,y^2+O(y^3).
\]
For adjacent intervals of length $y$, the probability of a switch in
each, divided by the independent prediction, tends to
\[
 \lim_{y\downarrow0}\frac{1-2p(y)+p(2y)}{(1-p(y))^2}
 =\frac{11}{48\alpha^2}\sqrt{\frac{\pi}{24}}=0.84978\ldots .
\]
\item \emph{Rare changes.} On finite matrices the linear term for
the change probability holds for \emph{every} sequence $y_n\downarrow0$
through positive values. Given change, $2m_{\sigma_\eta}^2/(3n)$
converges to a gamma variable of shape $3/4$ and rate one.
This needs a separate argument: a vanishing error in weak convergence
can be large compared with $y_n$.
\end{itemize}
There is a further consistency test. On a single realization of the
continuum experiment $X(y)/y^{2/3}$ tends almost surely to the
constant in \eqref{eq:constant} as $y\to\infty$
(Corollary~\ref{cor:join}).

\subsection{Related work and proof strategy}
The first switch depends on the gaps to individual rivals and on
how their random scores depend on each other.
To count the rows that change at larger amplitudes we need control
of many near optimizers at once.

\smallskip\noindent\emph{Forcing a change versus perturbing costs.}
Aldous and Percus~\cite{AP} and Pagnani, Parisi and
Rati\'eville~\cite{PPR} studied the cost of moving away from an
optimum by penalizing its edges. See also
\cite[\S7.6]{AB}. The hard-quota curve gives the least excess cost
when at least a prescribed fraction of partners must change on the
given instance. For exponential costs, D'Ambrosio
\cite[Theorems~2, A and~B]{DA} and the author in Paper~I
\cite[Theorems~1.2, 1.3 and~17.1]{PaperI} independently obtained
the limiting quota curve and its cubic coefficient (size limit first)
for both square assignment and matching on the nonbipartite complete
graph. Both works also give cubic-order bounds for square assignment
above the square-root scale \cite[Theorem~1]{DA}, \cite[Theorem~5.1]{PaperI}.
As recorded in \cite[\S14]{PaperI}, we learned of D'Ambrosio's
preprint during final preparation of Paper~I.

D'Ambrosio proves almost sure uniform convergence in absolute error
of the hard-quota curve in both models \cite[Theorem~A]{DA}. For square assignment,
Paper~I gives a uniform relative equivalent when the required number
$k$ of changes satisfies $\sqrt n\ll k\ll n$, and a random limit at
the square-root scale \cite[Theorems~1.1 and~12.1]{PaperI}.

The Gaussian proofs here build on Paper~I. We use \cite{DA} for
comparison of results and methods, particularly the parallel tree
arguments in Section~\ref{sec:tree}, not as a proof input.
For a common surcharge on the original edges the first switch
has an exponential limit \cite[Theorem~3.13]{PaperI}.
Its slopes are proportional to displacement, unlike the centered
Gaussian slopes here. A quota retains only the lower cost envelope.
An assignment discarded by this operation can win \eqref{eq:lines}; knowing the cubic coefficient
does not identify $c_{\rm G}$.

Chatterjee and Ray~\cite[\S3.5]{CR} study packing and perturbations
in single-entry blocks. Friedlander~\cite[Corollaries~4.1--4.2]{Fried}
studies the smallest adversarial perturbation of a smoothed objective,
with an exponential limit under neutrality or near neutrality.
Here all coordinates change along one random direction from an
exponential matrix. We study the small loss of overlap, not
decorrelation in the sense of disorder chaos in spin glasses
\cite{Chatterjee}. Houdayer and Martin \cite[p.~4]{HM} observed
square-root sizes numerically for low-energy changes in random-link
matching. The comparison of a random perturbation with an excitation
gap also has a precedent in spin glasses \cite[pp.~2--3]{KB}.

\smallskip\noindent\emph{A random tree for the critical process.}
Section~\ref{sec:finite} computes the mean saving from the chance
of using a row minimum and bounds a weighted count of competitors.
Section~\ref{sec:critical} uses the \emph{proof} of Paper~I's
bounded-cost list convergence, retaining the shared paths needed
for the finite Gaussian metric \cite[(1)--(2)]{MS}. A stationary
reflected motion of the entries lets us change the origin. Its
correction is of critical order, but is identical on every relevant
assignment. This yields a marked invariance related to the competing
particle systems of \cite{AA} and to \cite[Theorem~1]{Panchenko};
we do not assume spin-glass overlap identities.
Section~\ref{sec:switches} obtains the switch law. Its positive
slope bias has a direct precedent in the spin-glass formula
of \cite[(69)--(72)]{LDMW}. Nonexponential waiting occurs also
in other envelopes, for example the Smith model in
\cite[Example~6]{DRS} and the Burgers void law in
\cite[(101)--(103)]{Valageas}. Here the second coefficient includes
a cycle made from two proposals, missed by counting pairs of
one-proposal competitors alone.

\smallskip\noindent\emph{A different tree for the coefficient.}
The argument for Theorem~\ref{thm:window} starts afresh in
Section~\ref{sec:tree}. At fixed $t$ we couple two matchings on a
Poisson weighted infinite tree. The perturbed edge lengths can be
negative. The two recursive fields have different marginals, but
a projection of their difference selects a classical diffusion
flame profile \cite{Linan,Rasmussen,Koza}. The identification of
this profile with the response is the point of the calculation.
A fixed-$t$ limit supplies no rate as $t$ decreases. To remove the
order of limits, Sections~\ref{sec:transport} and~\ref{sec:window}
compare sizes at equal $L=nt^{4/3}$, the scale of collisions
between explored paths. We transport full competitors and couple
their Gaussian scores, then show that close scores force close
displacements near the optimum. The comparison uses intermediate
estimates in the proof of Paper~I, Lemma~11.5, not only its
conclusion about maximal values.

Thus the critical results through Section~\ref{sec:switches} require
neither the infinite-tree calculation nor the comparison at equal
$L$. The two arguments meet in Section~\ref{sec:connection}.
Throughout, numbered references to Paper~I use its extended first
edition. For other references with more than one version, equation
and page locators refer to the linked preprints unless indicated.

\section{Two finite estimates}\label{sec:finite}

We need the mean saving even when a change is very unlikely.
The first estimate uses a single row of the original matrix. The
second counts all competitors in coordinates centered on the optimum.
It is important to do the conditioning in that order: entries in the
original row are independent, entries in an aligned row are not.

\subsection{The cheapest entry of a row}

Let $J$ minimize $Y_{1j}$ over $j$. For $s>0$ let $p_s,F_s$ be the
density and distribution function of a single entry of $Y+sG$.
Write $\phi,\Phi$ for the standard normal density and distribution
function. In this subsection $\sigma_s$ uses noise amplitude $s$,
not $s/n$.

\begin{proposition}\label{prop:energy}
Let $f(s)=\E C(Y+sG)$. Then
\begin{equation}\label{eq:rowhit}
 -\frac{f'(s)}{n^2s}=a_n(s):=\PP\{\sigma_s(1)=J\}-\frac1n,\qquad
 a_n(0+)=\frac{n-1}{2n}.
\end{equation}
For $t=n\eta>0$ and $K=34^{2/3}$,
\begin{equation}\label{eq:quarter}
 \left|\frac{\E M_\eta}{t^2}-\frac{n-1}{4n}\right|
 \le \frac{3K}8 t^{2/3},\qquad
 \left|\frac{\E R_{\sigma_\eta}}{t^2}-\frac{n-1}{4n}\right|
 \le \frac{11K}8 t^{2/3}.
\end{equation}
In particular both normalized means tend to $1/4$ whenever $n\to\infty$
and $t\to0$, with no lower bound on $t$.
\end{proposition}

\begin{proof}
Delete row one and column $j$ to get the minor optimum $B_j$ of
$Y+sG$. The first cell is used precisely when its entry is below
\[
 T_s=\min_{j\ne1}\{Y_{1j}+sG_{1j}+B_j-B_1\},
\]
apart from null ties. This threshold is independent of $(Y_{11},G_{11})$.
Given the other rows, each of the $n-1$ shifted entries has density
at most one. Thus, also for $s=0$ and for the analogous threshold at
any cell,
\begin{equation}\label{eq:strip}
 \PP\{T_s\in I\}\le(n-1)|I|\qquad\text{for every interval }I.
\end{equation}

At fixed $s$ the optimizer is almost surely unique and the integrable
Lipschitz constant $\max_\pi|\langle G,\pi\rangle|$ permits
differentiation under the expectation. Integrating $g\phi(g)$ up to
$(T_s-Y_{11})/s$ gives $-\phi((T_s-Y_{11})/s)$. Averaging and summing
over entries yields
\[
 f'(s)=\E\langle G,\sigma_s\rangle=-n^2s\,\E p_s(T_s).
\]
This is the single-jump Gaussian boundary term; compare
\cite[Lemma~5]{Tibshirani}. The exponential law now removes the need
for a limiting threshold distribution. Indeed
$p_s(u)+F_s(u)=\Phi(u/s)$, by conditioning on the Gaussian shift.
Moreover $\E F_s(T_s)=1/n$ by symmetry in the original array.

To compute the chance of using the original row minimum, condition
by column symmetry on $J=1$. Subtract $Y_{11}$ from \emph{every}
entry of the noisy first row. Selection is unchanged, the first
entry becomes $sG_{11}$, and memorylessness restores the original
law of all the variables forming $T_s$, independently of $G_{11}$.
Thus the hit probability is $\E\Phi(T_s/s)$, proving the first
identity. The noiseless reduction to a single zero is classical
\cite[\S4.1]{LW00}; the noiseless hit probability
is $(n+1)/(2n)$ by \cite[p.~17]{LW03}. Almost sure uniqueness at
zero gives the second identity.

Finally, independence of $G$ and $\sigma$ gives
\begin{equation}\label{eq:meanidentities}
 \E M_\eta=f(0)-f(\eta)=n^2\!\int_0^\eta s a_n(s)\,ds,\qquad
 \E R_{\sigma_\eta}=t^2 a_n(\eta)-\E M_\eta .
\end{equation}
Both quantities are nonnegative, and $0\le a_n\le1$.
The expected-disagreement bound of \cite[Theorem~4.1]{PaperI},
which allows randomized rules, gives
\[
 |a_n(s)-a_n(0+)|\le\PP\{\sigma_s(1)\ne\sigma(1)\}
   =\E d_{\sigma_s}
 \le K(\E R_{\sigma_s})^{1/3}\le K(ns)^{2/3}.
\]
Integrating this bound in \eqref{eq:meanidentities} and using it
once more at the endpoint proves \eqref{eq:quarter}.
\end{proof}

For just the two limits in Proposition~\ref{prop:energy}, the
classical essential uniqueness theorem suffices. Indeed
$\E R_{\sigma_s}\le t^2$ for all $0<s\le\eta$. The farthest
assignment within excess $t$ of the minimum, with deterministic
tie-breaking, has expected cost tending to the limiting optimum.
Its expected distance tends to zero by \cite[Theorems~1 and~4]{Aldous}
(on a violating subsequence extend the rule at the other sizes by
cyclically shifting the optimal columns). The probability that
$R_{\sigma_s}>t$ is at most $t$, uniformly in $s$. Thus
$\sup_{0<s\le\eta}\E d_{\sigma_s}\to0$. Theorem~3 of \cite{Aldous}
also gives the limiting noiseless hit probability directly.

\subsection{Counting assignments before sampling the noise}

We specify the part of the exponential representation used below.
Permute the columns so that $\sigma$ is the identity, and choose
an independent uniform root $o$. Arc $ij$, $i\ne j$, has weight
$Y_{ij}-Y_{ii}$; a directed cycle has positive total weight by
uniqueness of $\sigma$. Let $T$ be the almost surely unique tree
of shortest paths to $o$, directed towards the root. Put
$q_i=-\operatorname{dist}(i,o)$, $D_i=nY_{ii}$ and
$U_i=n(q_i-\bar q)$, where $\bar q$ is the average. Rank rows and
aligned columns together in decreasing order of $U_i$. The resulting
coordinates will be called the \emph{chart}. Relabel $G$ in the
same way: it is still an independent Gaussian array given the chart
and costs. See Mordant \cite[Lemma~2.1]{Mordant} for the rooted
change of variables with uniform costs, Atashbar \cite[\S18]{Atashbar}
for exponential costs with a fixed root, and
\cite[Theorem~2.4]{NPS} for the related column-deletion spacings.
We use the joint formulation and normalization of Paper~I.

Write $a_{ij}=(D_i+U_j-U_i)/n$. The reduced cost $Y_{ij}-a_{ij}$
is zero on the diagonal and on parent arcs. Elsewhere it is
\begin{equation}\label{eq:chart}
 (-a_{ij})_++\xi_{ij},\qquad
 \xi_{ij}\ \text{independent rate-one exponentials given }(o,T,U,D),
\end{equation}
by \cite[Proposition~3.5]{PaperI}. An arc with $a_{ij}>0$ is
\emph{eligible}; the eligible columns, including the diagonal,
form a prefix of each row. The potentials telescope on a permutation,
so its reduced costs sum to $R_\pi$. Call a moved arc other than a
parent arc a \emph{jump}; let $k_\pi$ count these. Cutting a cycle
at the heads of its jumps leaves disjoint \emph{climbs}, each a
nonempty sequence of vertices following parents, possibly just one
vertex. Their total number of vertices is $m_\pi$.

\begin{lemma}\label{lem:laplace}
For $n\ge70$, $\lambda,v>0$, $a=n/(1+\lambda)$ and $2\le m\le n$,
\begin{align}
 \E\sum_{\pi:m_\pi=m} v^{k_\pi}e^{-\lambda R_\pi}
 &\le 500va(1+va)^{m-1}e^{-2m^2/(9n)},\label{eq:laplace}\\
 \E\sum_\pi v^{k_\pi} e^{-\lambda R_\pi}
 &\le 1+2500va\sqrt n\,\exp(9nv^2a^2/8).\label{eq:lapsum}
\end{align}
\end{lemma}
\begin{proof}
For a prescribed ordered composition of $m$ into $k$ climb lengths,
the expected number of ordered starts with existing disjoint climbs
is at most $500n^k e^{-2m^2/(9n)}$ by the sampling bound of
\cite[Lemma~4.2 and (4.3)--(4.5)]{PaperI}; for $m=2$ use the
trivial bound $n^k$. There are at most $k!$ wirings of the tops
to the starts. Across all ordered compositions each valid permutation
occurs in exactly $k!$ orders, even with repeated lengths. For each valid wiring determined
before the residuals are read, \eqref{eq:chart} gives the Laplace
factor at most $(1+\lambda)^{-k}$. Sum
$\binom{m-1}{k-1}(va)^k$ over $k$ for \eqref{eq:laplace}.
Use $(1+va)^{m-1}\le e^{vam}$ and complete the square about
$9nva/4$. The shifted Gaussian lattice sum is at most
$1+3\sqrt{\pi n/2}\le5\sqrt n$. The identity contributes one.
\end{proof}

\subsection{Why the exponent is two thirds}
Here is a short proof at the level of expectations, independent of
the two limiting trees. Set $b=t^{2/3}$, $\lambda=n/b$, and choose
$r>0$ by $\lambda r=2a+\lambda^2\eta^2$, with $a$ as in the lemma.
The noise reward $N_\pi=\eta\langle G,\sigma-\pi\rangle$ has
conditional variance $2\eta^2m_\pi$. For this calculation use just
the bound $n^k$ on ordered starts in the proof of
Lemma~\ref{lem:laplace}, valid at every size. The contribution at
$m\ge2$ before the noise and penalty is then at most
$a(1+a)^{m-1}\le a e^{am}$. Hence
\[
 Q=\sum_\pi e^{\lambda(N_\pi-R_\pi-rm_\pi)},\qquad
 \E Q\le1+a\sum_{m\ge1}e^{-am}\le2 .
\]
Keeping the actual winner in this sum gives
$M_\eta\le rn d_{\sigma_\eta}+\lambda^{-1}\log Q$.
Since $rn\le3b^2$ and $\lambda t^2=nb^2$, Jensen's inequality gives
\[
 \frac{\E d_{\sigma_\eta}}b
 \ge\frac13\left(\frac{\E M_\eta}{t^2}-\frac{\log2}{nb^2}\right).
\]
Together with the upper bound in the proof of
Proposition~\ref{prop:energy}, this puts the limiting lower and upper
ratios between $1/12$ and $34^{2/3}$ when $t\to0$ and $nb^2\to\infty$.
The comparison of full assignments below will identify the common
limit and control the realized displacement, not just its mean.

\section{The critical process}\label{sec:critical}

Keep the same noise for all amplitudes, positive and negative. Put
$h=n^{-7/4}$ and give each assignment three marks:
\[
 X_\pi=m_\pi/\sqrt n,\qquad Z_\pi=n^{3/2}R_\pi,\qquad
 B_\pi=n^{-1/4}\langle G,\sigma-\pi\rangle .
\]
Thus $F_n(y)=n^{3/2}M_{yh}=\max_\pi(yB_\pi-Z_\pi)$.
Write $\pi_n(y)$ for the winner, taking the larger slope at a tie,
and $(X_n,Z_n,B_n)(y)$ for its marks. We use the same convention
in the limit. The main issue in passing to that limit is not the
variance $2X_\pi$ of a single slope. Two near-optimal assignments
can follow a common path for much of their length. They must see
the same noise there.

\subsection{The limiting experiment}
We recall the rescaled Brownian continuum random tree (CRT) and
proposals of \cite[\S12]{PaperI}, using the reduced-tree convention
of Aldous \cite{CRT}. Set $q=4/3$, $\rho=2/3$.
Let $0=S_0<S_1<\cdots$ be the origin followed by the points of a
Poisson process of intensity $qt\,dt$. Grow a segment of length
$S_1$ from the root. Attach each subsequent segment of length
$S_j-S_{j-1}$ independently given the lengths and preceding tree,
uniformly in preceding arc length. Label the new tips. The reduced
trees (unions of paths to the root) have consistent, exchangeable
laws, so we may use countably many prescribed tip labels.

Use one sequence of tips to grow the \emph{base}. On each new base
segment place an independent Poisson process of proposals of intensity
$\rho\,d\ell\,dz$, where $\ell$ is length and $z>0$ is cost. Each
proposal jumps from its position, the source, to a fresh tip, its
destination. Precisely, reserve a separate disjoint sequence of tip
labels for each segment, assigning them in order of increasing cost.
Generate the Poisson processes by restricting independent measures
on the positive quadrant to the respective segment lengths. Read all
paths in the joint reduced trees. Revealing a destination does not
generate more sources: only discovery by the base sequence does.

A configuration $\gamma$ uses a finite set of proposals. Join them
in directed cycles by climbing from each destination towards the root
to the next source. All climbs must exist and be vertex-disjoint,
including between cycles. Thus the wiring, if valid, is unique:
each climb must stop at the first selected source encountered.
Let $k_\gamma$ be the number of proposals, $Z_\gamma$ their total
cost and $A_\gamma$ the union of the climbs. Include the empty
configuration with zero marks.

Given this landscape (tree and proposals), take one centered Gaussian
random measure $W$ with control measure $\ell$ on the skeleton.
Only countably many sets are needed: subdivide any finite reduced
tree at the relevant sources and add independent normal increments
of variance equal to piece length. These prescriptions are consistent.
Set
\begin{equation}\label{eq:crtdef}
 X_\gamma=\ell(A_\gamma),\qquad B_\gamma=\sqrt2\,W(A_\gamma),
 \qquad F(y)=\max_\gamma(yB_\gamma-Z_\gamma).
\end{equation}
The conditional covariance and the limiting distance are
\begin{equation}\label{eq:crtmetric}
 K_{\gamma\delta}=2\ell(A_\gamma\cap A_\delta),\qquad
 D_{\gamma\delta}=\ell(A_\gamma\triangle A_\delta)
 =X_\gamma+X_\delta-K_{\gamma\delta}.
\end{equation}
Write $I(y)$ for the winning label, $(X,Z,B)(y)$ for its marks
and $D(u,v)=D_{I(u),I(v)}$.

\begin{theorem}\label{thm:critical}
Almost surely only finitely many labels can win on each compact
interval. On every deterministic compact interval the following
convergences hold jointly in distribution.
\begin{enumerate}[label=(\roman*)]
\item $F_n\to F$ uniformly, and
\[
 (X_n,Z_n,B_n,\mathbf1_{\{\pi_n\ne\sigma\}})
 \longrightarrow (X,Z,B,\mathbf1_{\{I\ne\varnothing\}})
\]
in the Skorokhod $J_1$ topology, with one time change for all coordinates.
\item The ordered switch times, successive winning marks and matrix
of pairwise distances $\sqrt n\,d(\pi,\tau)$ between those winners
converge to the corresponding list with distances \eqref{eq:crtmetric}.
List length has the discrete topology. Evaluations at finitely many
deterministic amplitudes converge also along convergent sequences
of amplitudes.
\item The conditional laws of these outputs given $Y$ converge
in distribution as random probability measures, with the weak
topology, to the conditional laws given the landscape. This includes
joint convergence for any fixed number of independent noise replicas
on the same matrix.
\item Polynomial moments of the marks and saving at fixed amplitudes
and of their compact suprema converge, as do mean switch counts.
In particular,
\begin{equation}\label{eq:crtmoment}
 \E F(y)=\E Z(y)=y^2/4,\qquad \E B(y)=y/2 .
\end{equation}
\end{enumerate}
There are infinitely many switches in each direction. Every fixed
number of successive positive switch times and marks converges jointly.
The first positive switch enters a single cycle.
Its time $T_*=\min_{\gamma:B_\gamma>0}Z_\gamma/B_\gamma$
has an absolutely continuous law even
conditionally on the landscape, almost surely. For $y>0$,
\begin{equation}\label{eq:crtp}
 p(y)=\PP\{X(y)=0\}=\PP\{T_*>y\}
 =\E\,\PP_W\{B_\gamma<Z_\gamma/y\text{ for all }\gamma\ne\varnothing\}.
\end{equation}
The inner probability lies strictly between zero and one almost surely
and is not constant.
\end{theorem}

More generally, to obtain the winner law at $y$, integrate the
centered Gaussian law with covariance $K$ over the regions
$y(b_\gamma-b_\delta)>Z_\gamma-Z_\delta$ for all $\delta\ne\gamma$,
recording the corresponding marks, then average over the landscape.
Neither independent slopes nor a covariance averaged over trees
implements this rule.

\subsection{Proof of the process limit}
\begin{proof}[Proof of Theorem~\ref{thm:critical}]
\emph{Convergence with a cost cap.} Let $M(\pi)$ denote the moved rows. Conditional on $Y$,
\begin{align}
 \Cov(B_\pi,B_\tau\mid Y)
 &=\frac{|M(\pi)\cap M(\tau)|
 +|\{i\in M(\pi)\cap M(\tau):\pi(i)=\tau(i)\}|}{\sqrt n}
 \notag\\
 &=X_\pi+X_\tau-\sqrt n\,d(\pi,\tau).
 \label{eq:crtfinite}
\end{align}
This is the centered Gaussian assignment covariance
\cite[(1)--(2)]{MS}: a common moved row shares the old entry and possibly the new
one. In a common aligned chart, every moved row except a jump source
uses its parent edge. Hence each numerator count differs from the
number of common parent edges by at most $k_\pi+k_\tau$. Alignment
uses no noise.

Fix $Z\le T$ and first restrict jump sources to the subtree spanned
by the root and $a$ independent uniform base tips. We use the
\emph{proof} of \cite[Theorem 12.1, \S\S12.1--12.2]{PaperI}, not
just convergence of the optima there. We spell out which data survive.
Realize each $\xi_{ij}$ in \eqref{eq:chart} as the first point of
an independent rate-one Poisson process, adding independent dummy
processes for diagonal and parent pairs. Raw points are \emph{all}
arrivals, before the eligibility shifts. From the base vertex set $S$
the raw count through scaled cost $T$ is conditionally Poisson
of mean $T|S|/\sqrt n$, tight for
fixed $a,T$. Their sources and destinations are uniform on $S$ and
on all labels, respectively. Repeats, diagonal or tree pairs, and
ineligible points of bounded true cost have probability tending to
zero on this restriction. For the eligibility test first reveal
the extra \emph{unconditional} destination tips, bounding their number
before passing to the limit. On the base subdivided by these tips the
empirical prefix fractions converge in position and mark to length
times $2u\,du$ on $[0,1]$. The destination ranks converge to
independent uniforms independent of the tree. Sampling sources from
these empirical measures therefore thins at rate
$\int_0^1 u\,2u\,du=\rho$. Sampling eligible tips before revealing
their paths would not justify this step.

Subdivide further at the sources. Almost surely the limiting pieces
have positive lengths and distinct sources avoid tips and branch
points. On a fixed shape with this ordering, existence, disjointness
and the pieces shared by any two families of climbs are combinatorial
tests. All intersection lengths are sums of piece lengths. Counting
vertices instead of edges costs at most $k_\pi/\sqrt n$ in $X_\pi$.
Thus \eqref{eq:crtfinite} gives convergence of the whole list
$(X,Z,k)$ with its Gram matrix, ordered by cost. Distinct subsets
have distinct costs and none hits a fixed positive cap, by the joint
density of proposal costs on ordered simplices. These null assertions
extend by countable exhaustion.

We need convergence of \emph{expected counts} as well. Here are the
details strengthening the exhaustion in \cite[\S12.2]{PaperI}.
For fixed $T$, the expected number with $X>M$ or $k>k_0$ tends
uniformly to zero as both cuts increase: multiply the Laplace
weight at $\beta=n^{3/2}$ by $e^T$ and use Lemma~\ref{lem:laplace}
with $v=2$, summing its Gaussian bound in $m/\sqrt n$.
For fixed remaining $k$, let $d_a(v)$ count vertices before first
hitting $S$ on the climb from $v$. A missed configuration has a
climb ending outside $S$, with at most $d_a(v)$ choices of length.
Order the starts, mark such a climb, allow all wirings, and bound
the cost probability for each valid code by $(Tn^{-3/2})^k$.
The expected number missed is at most
\[
 k\,k!\,n^k(M\sqrt n)^{k-1}(Tn^{-3/2})^k\,\E d_a(U)
\]
for an independent uniform tip $U$. By the reduced-tree limit and
the one-climb Gaussian height bound \cite[(4.5)]{PaperI},
$\E d_a(U)/\sqrt n\to\E(S_{a+1}-S_a)$, which tends to zero since
the squared lengths $S_j^2$ have independent exponential increments
and $S_a\to\infty$.

For fixed $a,T$, the restricted count including the optimum is
bounded by $2^N$, with $N$ the raw Poisson count, including dummy
pairs and repeats: use the first point of each selected arc, and
recall uniqueness of the wiring. Its dominating second moment is
$\E\exp(3T|S|/\sqrt n)$, uniformly bounded by the same height bound
and H\"older's inequality applied to the $a$ tip heights.
Approximation in mean therefore gives uniform integrability of the
full capped counts. On the CRT the restricted lists increase to
the full list, with uniformly bounded expectations by truncation
and convergence. Thus the capped list is almost surely finite,
and we may remove $a$ on both sides.

On each finite list the positive semidefinite square root of the
Gram matrix applied to a fresh standard normal vector realizes
all slopes continuously, even at rank loss. This proves marked
list convergence, also for independent replicas. For conditioning,
discard the jump counts: by \eqref{eq:crtfinite} the full capped
list of costs, lengths and covariances is a function of $Y$ alone.

\emph{Removing the cap.}
For $\lambda>0$, $v\ge1$, $l,s\ge0$ we have, uniformly in $n$,
\begin{equation}\label{eq:crttail}
 \E\sum_{\pi\ne\sigma} v^{k_\pi}
 e^{lX_\pi+s|B_\pi|-\lambda Z_\pi}\le C_{\lambda,v,l,s}.
\end{equation}
Indeed the absolute normal tilt costs at most $2e^{s^2 X_\pi}$.
Lemma~\ref{lem:laplace} at $\beta=\lambda n^{3/2}$ bounds the
left side for $n\ge70$ by
\begin{equation}\label{eq:crtbound}
 \frac{1000v}{\lambda\sqrt n}\sum_{m=2}^n
 \exp\!\left\{(v/\lambda+l+s^2)m/\sqrt n-2m^2/(9n)\right\}.
\end{equation}
Smaller sizes are harmless. Truncating the sum on capped lists,
then increasing truncation and cap, gives \eqref{eq:crttail} on
the CRT as well.

Any label within $H\ge0$ of the best score somewhere on $[-A,A]$
has $Z\le A|B|+H$, since the empty line scores zero. On this event
$e^{H+A|B|-Z}\ge1$. Thus \eqref{eq:crttail} gives exponentially
decaying expected counts in each of $X,Z,|B|,k$, even with fixed
polynomial weights. In particular the expected number of such labels
with $Z>T$ is at most $C_A e^{H-T/2}$.
This proves local finiteness simultaneously on all compacts and
uniform integrability of every power of the winning suprema in
absolute value ($0\le F\le A|B|$ there). Each line wins on at most
one interval. The switch count is therefore bounded by the capped
count plus the number of discarded contestants, uniformly integrable
by the preceding mean approximation.

\emph{Continuity of the envelope.}
In any finite family, each proposal has a private interval of positive
length next to its destination tip in the enlarged reduced tree,
stopping before any source or branching. A configuration uses this
interval exactly when it uses the proposal. Consequently the path
indicators are distinct binary vectors on the subdivision. Any three
are affinely independent: the line through two binary vectors contains
no third. Slope differences thus have positive variance, and the two
differences for a triple have nonsingular covariance. Almost surely
there are no equal slopes, no triple crossings and no ties at any
specified deterministic time (at zero use distinct costs). Take a
countable union; the finite analogue uses incidence matrices.

On a finite list isolate each winning crossing in a small interval
where all other lines have a strict gap. On the remaining compact
pieces the winner has a uniform gap. Perturbing the list therefore
preserves the sequence and moves the switch times continuously;
matching the times piecewise linearly gives the asserted $J_1$
convergence. The envelope itself varies uniformly. The same coupling
by a common normal vector proves weak continuity of the conditional
output laws at almost every limiting unmarked list, by bounded
convergence. Under the same-noise coupling the expected bounded
Lipschitz distance between capped and full conditional laws is at
most twice the unconditional omission probability. The cap can thus
be removed for these random measures too. Uniform integrability now
gives the moment claims. Proposition~\ref{prop:energy} at $|y|h$,
sign symmetry and $yB=F+Z$ give \eqref{eq:crtmoment}; at zero
all marks vanish.

\emph{The first switch and survival.}
Local finiteness gives a strictly positive initial holding time.
To see that the winning slopes are unbounded, it suffices to use
the first base segment and its destinations in proposal cost order.
By exchangeability, omitting the other labels gives the line-breaking
law again. Given the growth times in this sequence, attachment
locations are independent uniform length draws (in order of segment
creation), independent of the uniform sources on the first segment.

Choose disjoint open intervals there of lengths $cS_1/j^2$,
$j\ge1$, with $c>0$ small. In each, some proposal has its source
in the rootward quarter and its destination attached directly in
the tipward quarter. Indeed for each interval the independent trial
probabilities conditional on the growth times are a positive constant
divided by the preceding total length, asymptotic in the denominator
to $\sqrt{2i/q}$ at step $i$ by the strong law. Use divergence and
a countable intersection. Choose one such loop per interval without
looking at $W$. Their paths are disjoint, and their slopes divided
by $\sqrt{2X}$ are independent standard normals. Retaining those
with standardized slope at least one gives divergent total slope:
each contributes at least $\sqrt{cS_1}/j$, and the centered thinned
harmonic series has summable variances. Every finite subcollection is
feasible at finite cost. A line of arbitrarily large slope eventually
beats all lines of any bounded smaller slope, since costs are
nonnegative. This proves infinitely many switches, also to the left
by symmetry. Exhausting $[0,A]$ gives the fixed-order convergence
(assign absent finite-system switches time infinity and a cemetery
mark).

The first crossing is therefore attained. The entering label has
just one cycle, since its cycles are individually feasible and their
scores add: otherwise several would tie zero. Conditional absolute
continuity follows by taking the countable union of the candidate
ratio laws on positive slopes. A line once strictly above zero
remains so at larger positive times, proving \eqref{eq:crtp}.

Given the landscape, the marginal probabilities of beating zero
at $y>0$ are almost surely summable by \eqref{eq:crttail}. For a
finite family the events of not beating zero are decreasing in
independent increments on the subdivision. Their intersection
probability is at least the product of their probabilities, by
conditioning successively on coordinates and using nonnegative
covariance of two decreasing functions of one variable. The infinite
product is positive by summability, and one loop already gives a
strict upper bound below one. For each $j$, with positive probability
$1\le S_1\le2$, the first $j$ proposals on the first base segment
realize the quarter restrictions on $j$ separate intervals and their costs
are small enough that $Z/(y\sqrt{2X})\le1$ for each loop.
On this event conditional survival is at most $\Phi(1)^j$ by
independence, where $\Phi$ is the standard normal distribution
function. Hence survival is not deterministic.
\end{proof}

\subsection{Changing the origin of the noise}
The intrinsic list consists of all labels ordered by cost, with
their marks and mutual distances, forgetting the proposal identities,
jump counts and underlying tree. The next symmetry is stronger than
stationarity of switch times.

\begin{theorem}\label{thm:stationary}
For every deterministic $a$, replace the marks by
\begin{equation}\label{eq:crtshift}
 Z'_\gamma=F(a)+Z_\gamma-aB_\gamma,\qquad
 B'_\gamma=B_\gamma-B(a),\qquad X'_\gamma=D_{I(a),\gamma}.
\end{equation}
Keep all distances, sort by new cost and discard the old indices.
The resulting intrinsic list has the original law. In particular, given the new costs and
distances, the new slopes are centered Gaussian with covariance
$X'_\gamma+X'_\delta-D_{\gamma\delta}$.

As a process in $s$, the following has the law of
$(F(s),B(s),X(s),Z(s))$, including the pairwise distances with
both arguments shifted:
\begin{equation}\label{eq:crtprocessshift}
 \begin{aligned}
 \big(&F(a+s)-F(a)-sB(a),\ B(a+s)-B(a),\\
      &D(a,a+s),\ F(a)-F(a+s)+sB(a+s)\big).
 \end{aligned}
\end{equation}
The switch process with positive marks
$J_s=D(s-,s)$ and $L_s=B(s)-B(s-)$ is stationary and invariant
under time reflection. Here $s-$ denotes the preceding winner.
Moreover
\begin{equation}\label{eq:crtexchange}
 (X(y),Z(y),F(y),B(y))\ \stackrel{d}{=}\
 (X(y),F(y),Z(y),B(y)).
\end{equation}
\end{theorem}

\begin{proof}
Translation by Gaussian noise does not preserve exponential costs,
especially near zero. Instead move each entry with initial position
$x=Y_{ij}$, velocity $v=G_{ij}$ and acceleration $-1$, reflecting
elastically at zero. More precisely, keep $e=x+v^2/2$ fixed, move
$v$ at speed $-1$ modulo $[-\sqrt{2e},\sqrt{2e})$, and set
$x=e-v^2/2$. In coordinates $(e,v)$ the density is proportional
to $\exp(-e)$ on this region, with unit Jacobian. Thus the position
and velocity arrays $(P,V)$ at time $ah$ have exactly the joint
law of $(Y,G)$, for either sign of $a$.

Compare $P$ with $Y+ahG$. Their difference, apart from the common
entry $-a^2h^2/2$, is a matrix $E$ supported on cells reflecting
between times zero and $ah$. On these cells
\[
 Y_{ij}\le |a|h|G_{ij}|+a^2h^2/2,\qquad
 |E_{ij}|\le C_a h(|G_{ij}|+h).
\]
The first bound is necessary to reach zero. It implies
$\sqrt{2e}\le |G_{ij}|+|a|h$, bounding the speed even for repeated
reflections. By independence and the unit density bound,
\[
 \E\sum_{ij}|E_{ij}|\le C_a n^2h^2=C_a n^{-3/2}.
\]
This error is only tight on the critical scale. We show it cancels
on the relevant assignments.

Fix a new cost cap $H>0$. Consider the union of the assignments
within $Hn^{-3/2}$ of the respective minima in the two arrays.
Their scaled deficits in $Y+ahG$ are at most
$H+n^{3/2}\sum_{ij}|E_{ij}|$, since differences of incidence
matrices have entries of magnitude at most one. Thus their original
$Z_\pi$ are uniformly tight by the near-winner estimate following
\eqref{eq:crtbound}: first bound the random deficit by a large
constant with high probability, then increase the original cap $T$.

Work in the original, unaligned array. For each cell let $T_{ij}$
be the value of that entry at which the best assignments using and
avoiding it tie. This threshold is independent of $(Y_{ij},G_{ij})$
and has density at most $n-1$ by \eqref{eq:strip}.
If any $\pi$ with $Z_\pi\le T$ differs from $\sigma$ on use of
this cell, then $|Y_{ij}-T_{ij}|\le Tn^{-3/2}$. The probability
of this on any reflecting cell is at most
\[
 2n^2(n-1)Tn^{-3/2}
 \E\big[|a|h|G_{11}|+a^2h^2/2\big]
 =O_a(Tn^{-1/4}).
\]
First let $n\to\infty$ for fixed $T$, then $T\to\infty$.
With probability tending to one, every member of the union uses
the same reflecting cells as $\sigma$.

On that event all cost differences on the union agree, so the
minimizers coincide and the two capped lists contain exactly the
same assignments. Slope differences agree too: off reflecting cells
$V-G$ is the constant $-ah$, and on them all incidence differences
vanish. Distances are unchanged. The list based on $(P,V)$ has the
original finite law; the other is exactly the finite transformation
\eqref{eq:crtshift} through new cap $H$.

To pass this transformation to the limit first use a large original
cap and the marked list convergence above. No two new costs tie
and none equals $H$: for $a\ne0$ use the nondegenerate Gaussian
differences for each pair of labels, and for $a=0$ use the cost
densities. The near-winner estimate bounds any omission through
new cap $H$ on both the finite and limiting sides. Increasing the
original cap proves the identity jointly for any finite set of new
caps, hence for the entire list by exhaustion.

Taking the envelope of the transformed lines gives
\eqref{eq:crtprocessshift}, with the larger-slope convention preserved
even at a crossing. Distinct path indicators and strict slope
increase give positive marks. Negating the noise reverses time,
exchanging the incident labels but preserving both jump marks.
Finally take $a=y$, $s=-y$ in \eqref{eq:crtprocessshift} and use
sign symmetry to obtain \eqref{eq:crtexchange}.
\end{proof}

\section{Rare changes and the law of a switch}\label{sec:switches}

A switch sampled by count need not look like the next switch seen
from the origin. We compute the former law by shrinking the observation
interval, then rule out exponential waiting times by a second-order
calculation. Throughout, $\phi$ is the standard normal density and
$\phi_{2x}$ the centered normal density of variance $2x$.

\subsection{Counting competitors}
We first compute the mean number of competitors in each region of
mark space. This does not assert that the competitors form a Poisson
process. In fact, two of them can use the very same proposal.

\begin{lemma}\label{lem:swcount}
The mean counting measure of CRT configurations with $k\ge1$ proposals,
in coordinates $(X,Z,B)$, is
\begin{equation}\label{eq:swcount}
 d\nu_k=\rho^k e^{-qx^2/2}
 \frac{x^{k-1}z^{k-1}}{((k-1)!)^2}\,\phi_{2x}(b)\,dx\,dz\,db,
 \qquad x,z>0.
\end{equation}
For configurations consisting of a single cycle it is $d\nu_k/k$.
\end{lemma}

\begin{proof}
The geometric fact we need is that climbs of prescribed lengths
$x_1,\ldots,x_k>0$ from sampled tips exist and are disjoint with
probability
\begin{equation}\label{eq:swclimbs}
 \exp\{-q(x_1+\cdots+x_k)^2/2\}.
\end{equation}
To see this, use a uniform labeled tree on $N$ vertices oriented to
a fixed root, with edge length $(qN)^{-1/2}$. A prescribed forest of
$m$ arcs directed toward component roots, with the fixed root among
them, occurs with probability $sN^{-m}$ if the root component has size
$s$. Indeed, contract the components. Each outgoing edge starts at
the component root and may end anywhere in the receiving component.
Thus a component tree with sizes $s_i$ and degrees $d_i$ has weight
$s\prod_i s_i^{d_i-1}$. Summing by the Pr\"ufer word gives
$sN^{N-m-2}$ extensions out of $N^{N-2}$ trees; the connected case
holds directly.

For $k$ fixed nonroot labels, a given binary nonplane reduced shape
(root of degree one) with specified integer edge lengths totaling $m$
therefore has probability
\[
 (N-k-1)_{m-k}(m+1)N^{-m},
\]
where the falling factorial assigns all other vertices of the span.
Dividing by the $(2k-1)$-dimensional mesh volume and expanding the
product gives $q^k x e^{-qx^2/2}$ at total scaled length $x$, uniformly
on compact positive boxes. These are exactly the line-breaking densities
of \cite[\S12.1]{PaperI}, of total mass one over all shapes, proving
reduced-tree convergence. Now take $m_i=\lfloor x_i\sqrt{qN}\rfloor$
and $m=\sum_i m_i$. For disjoint climbs avoiding the root, all $m$
successors must be distinct and avoid the starts and root. The forest
formula gives $(N-k-1)_m N^{-m}$, tending to \eqref{eq:swclimbs}.
Endpoints at a fork or the root have probability zero in the limit,
so the event is a continuity set.

For an ordered tuple of proposals integrate the sources against
$\rho$ times length, the costs against Lebesgue measure, and use
$k$ fresh destination tips. This factorial integration rule follows
on a finite base and bounded cost range by conditioning on the Poisson
count: exchangeability supplies the same fresh tips regardless of
the indices selected in cost order. Increase the base and cost range.
The length missing from any one ancestral line has mean
$\E(S_{a+1}-S_a)\to0$ after $a$ base tips, by line breaking; thus the
increasing bases cover these lines up to null length. This argument
also applies to several configurations on a specified tuple.

For each wiring integrate the source assigned to each tip by distance
up its ancestral line. Equation~\eqref{eq:swclimbs} leaves only a
function of total length, and the conditional slope density is
$\phi_{2x}$. The length and cost simplices give the two factorials
in \eqref{eq:swcount}. The $k!$ wirings cancel the ordering divisor
$k!$; just $(k-1)!$ wirings are cycles.
\end{proof}

\smallskip\noindent\emph{From counts to densities.}
For $y>0$ the law of $(X(y),Z(y),B(y))$ off the unchanged atom
has a density positive almost everywhere on $x,z>0,\ b>z/y$.
The law of $(X(T_*),T_*,B(T_*))$ has a density positive almost
everywhere on $x,t,b>0$. Indeed the former measure is dominated by
$\sum_k\nu_k$ on the indicated domain; for the latter use
$\sum_k\nu_k/k$ with $z=tb$ and Jacobian $b$, since the first
entrant is a cycle.

For positivity, double the proposal rate and retain proposals by
independent fair coins. Keeping their tips and the same Gaussian
field gives the original law, by exchangeability on each finite
restriction. Only finitely many configurations in the doubled process
beat zero at a fixed $A>0$ almost surely: their mean count is bounded
by \eqref{eq:crttail} with $v=2$ since doubling multiplies the
$k$th intensity by $2^k$. Any successful singleton can therefore
be isolated with positive conditional probability: retain it and
delete all other proposals appearing in successes. Deletion cannot
create a successful configuration. Every set of positive Lebesgue
measure in the stated domains receives positive expected singleton
count by \eqref{eq:swcount}, taking $A=y$ in the first case and
restricting to $t<A$ for some sufficiently large $A$ in the second.
An isolated success at $A$ is also the first entrant by $A$.

\smallskip\noindent\emph{Finite approximation of the path law.}
On $[-A,A]$ use $a$ base tips and draw a conditionally Poisson count
$N$ of mean $\rho T S_a$, with uniform base positions and independent
uniform costs on $[0,T]$. If $N>N_0$ return the empty line. Otherwise
extend by $N$ fresh tips, subdivide at the sources and draw independent
Gaussian increments of variance twice each piece length. Take the
envelope including the empty line and all valid subsets with
$k\le K_0,\ X\le M,\ Z\le T$. The total variation error for the entire
winning path with marks is at most
\begin{align*}
 &\sum_{k\ge1}
 \int_{\{z\le A|b|\}\cap\{k>K_0\ \mathrm{or}\ x>M\ \mathrm{or}\ z>T\}}
 d\nu_k + \PP(N>N_0)\\
 &\qquad +\E(S_{a+1}-S_a)
 \sum_{k=1}^{K_0}\frac{\rho^k T^k}{k!}
                    \frac{k M^{k-1}}{(k-1)!}.
\end{align*}
Indeed couple by restriction. The integral counts possible winners
outside the cuts. For a missed subset inside them mark one of its $k$
climbs whose source lies before first hitting the base. In the factorial
integral this gives at most the missing terminal length; dropping
disjointness leaves the other $k-1$ lengths in a simplex of total
at most $M$. This yields the last term, using the first $a$ tips as
reference while exhausting the tree. By \eqref{eq:crttail} the bound
can be made arbitrarily small by increasing first $K_0,M,T$, then
$a$, then $N_0$. This approximates the CRT, not the matrix-size error.

\subsection{A change in a short interval}

\begin{theorem}\label{thm:rare}
Put
\begin{equation}\label{eq:swalpha}
 \alpha=\frac{\rho}{\sqrt\pi}\int_0^\infty \sqrt{x}\,e^{-2x^2/3}\,dx
 =\frac{\Gamma(3/4)(3/2)^{3/4}}{3\sqrt\pi}.
\end{equation}
The probability of change from zero to $y$ is $\alpha y+O(y^2)$
as $y\downarrow0$ on the CRT, and $\alpha y_n+o(y_n)$ on finite
arrays for \emph{every} sequence $y_n>0$ tending to zero as
$n\to\infty$. In either case, suppressing finite subscripts, write
$X=X(y)$, $U=Z(y)/y$, $V=F(y)/y$. Conditional on change,
\begin{equation}\label{eq:swrare}
 \left(\frac23 X^2,\frac{U+V}{\sqrt{2X}},\frac{U}{U+V}\right)
 \ \Longrightarrow\
 \mathrm{Gamma}(3/4,1)\otimes\mathrm{Rayleigh}(1)
                     \otimes\mathrm{Unif}(0,1).
\end{equation}
The gamma rate is one and the Rayleigh density is $g e^{-g^2/2}$
on $g>0$. All polynomial moments of $(X,U,V,B(y))$ converge under
this conditioning. With conditional probability tending to one
there is exactly one switch in $(0,y]$, at time $yU/(U+V)$.
\end{theorem}

\begin{proof}
Call a nonempty label successful if $Z<yB$. The winner changes
precisely when some label succeeds, up to null endpoint ties.
Every label strictly above zero earlier is still successful at $y$.
For a singleton, \eqref{eq:swcount} gives the expected success
measure divided by $y$, in coordinates $x,u=z/y,g=b/\sqrt{2x}$:
\begin{equation}\label{eq:swsingle}
 \rho e^{-2x^2/3}\,dx\,\phi(g)\,dg\,
 \one_{\{0<u<\sqrt{2x}g\}}\,du .
\end{equation}
Its mass is $\alpha$. Integrating out $u$ weights the length by
$\sqrt{x}$ and the positive normal by $g$; given them the fraction
$u/(\sqrt{2x}g)$ is uniform. This gives \eqref{eq:swrare} since
$U+V=B(y)$.

\smallskip\noindent\emph{Controlling competing successes.}
Uniformly for $0<y\le1$, both on the CRT and for $n\ge70$, the
expected success count weighted by $e^{lX+s|B|}$ is $O_{l,s}(y)$
for fixed $l,s\ge0$, and $O_{l,s}(y^2)$ restricted to $k\ge2$.
Indeed on successes one may multiply by $e^{|B|-Z/y}\ge1$.
In \eqref{eq:crtbound} take $\lambda=1/y$ and increase $s$ by one.
With $v=1$ the bound is $O(y)$; with $v=1/y$ it is $O(1)$ and
removing $v^k$ on $k\ge2$ gains $y^2$. The same estimates transfer
by capped truncation to the CRT. They give moment control after
division by $y$, since $U,V\le B(y)$ on change.

The expected number of ordered pairs of distinct successful
singletons is $O(y^2)$. On the CRT integrate along both ancestral
lines, allowing overlap. The two cost integrals give
$y^2(B_1)_+(B_2)_+$, of conditional mean at most
$2y^2\sqrt{x_1x_2}$ by Cauchy--Schwarz. Tip heights have all moments.
On finite arrays list all possible one-jump returns $e$ from the
structural chart alone. By \cite[\S3]{PaperI},
\[
 X_e=x_e,\qquad Z_e=h_e+n^{3/2}\xi_e,
\]
where the shifts $h_e\ge0$ are known, zero exactly for eligible
returns, and the $\xi_e$ are independent rate-one exponentials
independent of the aligned noise. Conditional also on the noise,
the pair probability is at most $y^2 n^{-3}(B_e)_+(B_f)_+$.
Thus the expected pair count is bounded by
\[
 2y^2\,\E\left(n^{-3/2}\sum_e\sqrt{x_e}\right)^2
 \le 2y^2\,\E\left(n^{-1}\sum_i H_i^{3/2}\right)^2=O(y^2),
\]
where $H_i$ is one plus the depth of destination $i$, all divided
by $\sqrt n$. There is at most one return per length from each
destination. Use Jensen and the uniform random-start path bound
of \cite[\S4]{PaperI}.

Consequently the changed-winner measure differs from the expected
singleton success measure by $O(y^2)$ in total variation. Indeed
with two or more successful singletons their count is bounded by
the ordered pair count; with at most one, discrepancies require a
multiple-jump success. Outside these exceptional events a change
is a single crossing of zero. This proves the CRT assertions.

\smallskip\noindent\emph{Finite arrays at arbitrarily small amplitudes.}
Fixed-amplitude weak convergence alone cannot be divided by $y_n$.
Instead we use two facts about the shifts, with $\delta_x$ denoting
unit mass:
\begin{align}
 n^{-3/2}\E\sum_{h_e=0}\delta_{x_e}
 &\ \Longrightarrow\ \rho e^{-2x^2/3}\,dx,\quad x>0,
 \label{eq:swshifts}\\
 n^{-3/2}\E\#\{e:0<h_e\le L\}&\ \longrightarrow\ 0
 \qquad (L<\infty).\notag
\end{align}
Indeed the capped-list argument in Theorem~\ref{thm:critical}
excludes ineligible returns of bounded true cost with probability
tending to one, first on a finite base and then by exhaustion
\cite[\S12.2]{PaperI}. Uniform integrability of capped counts
gives disappearance in mean. Each positive shift at most $L$ has
conditional probability at least $1-e^{-n^{-3/2}}$ of appearing
below $L+1$, proving the second assertion. Each zero shift appears
below one with exactly that probability. Apply capped convergence
with jump counts and uniform integrability at cap one, then
\eqref{eq:swcount}, to obtain the first assertion.

For zero shifts the conditional density in $u$ divided by $y$ is
$n^{-3/2}e^{-yu n^{-3/2}}$ on $u>0$. Integrating the independent
standard normal $g$ and restricting to $0<u<\sqrt{2x}g$ now gives
\eqref{eq:swsingle} in the limit on bounded ranges, by
\eqref{eq:swshifts}. For $u\le L$ positive shifts contribute at
most $L n^{-3/2}\E\#\{0<h_e\le L\}$ in these units. The exponential
bounds control large $x,u,|b|$; for $g>R$ the residual density bound
gives at most
\[
 n^{-3/2}\E\sum_e\sqrt{2x_e}\int_R^\infty g\phi(g)\,dg,
\]
uniformly small by the height estimate above. The limit charges
neither $x=0$ nor $u=0$. Normalizing and using the pair estimate
completes the proof.
\end{proof}

\begin{proposition}[Fixing the landscape first]\label{prop:swfixed}
Order the nonempty labels by increasing standardized cost
$r_\gamma=Z_\gamma/\sqrt{2X_\gamma}$. Write $D_1,D_2$ for the two
smallest values and $\gamma_1$ for the minimizing label. Almost surely
in the CRT landscape, as $y\downarrow0$,
\[
 \PP_W(I(y)\ne\varnothing)\sim\overline\Phi(D_1/y),\qquad
 \PP_W(I(y)=\gamma_1\mid I(y)\ne\varnothing)\longrightarrow1,
\]
where $\overline\Phi$ is the standard normal upper tail. With finite
labels and margins ($n\ge3$), conditioning on the costs, the same ratio and
conditional probability tend to one in probability over the costs
for every $y_n>0$ tending to zero.
\end{proposition}

\begin{proof}
Completing the square gives
$S=\sum_\gamma e^{-r_\gamma^2/2}\le\sum_\gamma e^{X_\gamma-Z_\gamma}$
over nonempty labels. Its expectation is uniformly bounded by
\eqref{eq:crttail}. Thus bounded margin intervals contain finitely
many labels; the expected number with $r_\gamma\le R$ and
$Z_\gamma>T$ is at most $C e^{R^2/2-T/2}$ by the same estimate.
Ties are null: conditional on the geometry, distinct subsets give
different linear forms in the continuous proposal costs, even after
standardization (work on finite restrictions). On finite arrays
fix the identity of the optimum and use the nonproportional incidence
differences. There are infinitely many CRT loops, so
$0<D_1<D_2<\infty$ almost surely. Capped convergence and the escape
bound give $(D_{1,n},D_{2,n})\Rightarrow(D_1,D_2)$: first take $R$
large enough to contain two limiting margins with high probability,
then take $T$ large.

The first label succeeds with probability $\overline\Phi(D_1/y)$.
The probability any other succeeds is at most
$S\exp\{-(y^{-2}-1)D_2^2/2\}$ for $y\le1$. Dividing by the first
probability gives a vanishing bound, since
$\overline\Phi(t)\ge c(1+t)^{-1}e^{-t^2/2}$ for $t\ge0$ by integrating
over length $1/(1+t)$ above $t$. This is uniform with $S,D_2$ bounded
above and $D_2^2-D_1^2$ bounded away from zero, restrictions of
arbitrarily high probability for large finite arrays.
\end{proof}

\subsection{Switches sampled by count}

\begin{theorem}\label{thm:switches}
The mean counting measure of switches at $s$, marked by
$x=J_s$ and $g=L_s/\sqrt{2J_s}$, is
\begin{equation}\label{eq:swmarks}
 ds\,\rho e^{-2x^2/3}\,dx\,\sqrt{2x}\,g\phi(g)\,dg,
 \qquad x,g>0.
\end{equation}
The rate is $\alpha$ and the normalized mark law gives the first
two independent coordinates of \eqref{eq:swrare} after transforming
$x$ to $2x^2/3$. Finite expected switch counts converge to $\alpha$
times interval length on each fixed bounded interval.
\end{theorem}

\begin{proof}
Partition an interval into equal pieces of length $y$. Whenever the
endpoint labels of a piece differ, record their distance and slope
increment, standardized as above. Almost surely no division point is
a switch and eventually each piece contains at most one switch.
Thus sums of bounded continuous mark tests converge to the marked
sum and are dominated by the test bound times the integrable switch
count. Theorem~\ref{thm:stationary} identifies each piece's contribution
in law with that from zero. Apply Theorem~\ref{thm:rare} and dominated
convergence to get \eqref{eq:swmarks}; the finite assertion follows
from Theorem~\ref{thm:critical}.
\end{proof}

In raw slope units $b=\sqrt{2x}g$ the last factor is
$b\phi_{2x}(b)\,db$ for $b>0$. This is the positive jump weighting
proposed for spin-glass avalanches in \cite[eqs.~(69)--(72)]{LDMW},
here with the assignment density at zero excess. Integrating the
slope increment against \eqref{eq:swmarks} gives
$\rho\int_0^\infty x e^{-2x^2/3}\,dx=1/2$ per unit amplitude.
Summing increments from zero, integrating the slope and using
$Z=yB-F$ recovers \eqref{eq:crtmoment} independently of
Proposition~\ref{prop:energy}.

\subsection{Two neighboring intervals}

\begin{theorem}\label{thm:persistence}
The persistence probability $p$ is strictly decreasing and convex
from $p(0)=1$ to $p(\infty)=0$. As $y\downarrow0$,
\begin{equation}\label{eq:swcurvature}
 p(y)=1-\alpha y+\tfrac12\beta_2 y^2+O(y^3),
 \qquad \beta_2=\frac{11}{48}\sqrt{\frac{\pi}{24}}<\alpha^2.
\end{equation}
Thus the forward waiting time is not exponential and the switch
times are not Poisson. Two adjacent sufficiently short intervals of
equal length are less likely both to contain a switch than under
independence.
\end{theorem}

\begin{proof}
By stationarity $p(y)-p(y+h)$ is the probability of no switch on
$(-y,0]$ and at least one on $(0,h]$. This decreases weakly with
$y$, proving convexity by continuity. Positivity at all finite times
and decay to zero then give strict decrease. In particular the first
switch has a nonincreasing density version bounded by $\alpha$.

\smallskip\noindent\emph{Which witnesses contribute?}
A switch between zero and an endpoint of either sign occurs exactly
when some single cycle beats zero at that endpoint, ignoring null
ties: the score adds over cycles. For endpoints of magnitude at most
$y\le1$, cycles with at least three proposals contribute $O(y^3)$
in probability, since scaling the costs in \eqref{eq:swcount} gives
a factor $y^k$ and the sum at one is finite.

More generally a fixed pattern of successful one- or two-proposal
cycles on $j$ distinct proposals has expected count $O(y^j)$.
In the factorial integral every source lies on the union of the
$j$ ancestral lines, and every cost is bounded by $y$ times the
sum of the absolute slopes in the pattern. If $H$ is the sum of
the tip heights, the source volume is at most $H^j$ and the
conditional $j$th moment of that slope sum is $O(H^{j/2})$ by
Gaussian scaling. All moments of $H$ are finite.

To expand $1-p(y)$, count successful singletons, subtract unordered
pairs of successful singletons, and add successful two-proposal
cycles neither of whose proposals succeeds alone. The error in
expectation is $O(y^3)$: by inclusion-exclusion it is bounded by
triples of singletons, a counted cycle with an outside singleton,
pairs of distinct counted cycles, and the longer cycles already
discarded. The three retained expectations scale exactly as $y$,
$y^2$, $y^2$. This proves existence of the expansion with some
coefficient $\beta_2$.

To evaluate it, use unequal intervals. For $0<\eps\le1$ the
probability of switches on both $[-y,0]$ and $[0,\eps y]$ is
\[
 1-p(y)-p(\eps y)+p((1+\eps)y)
       =\beta_2\eps y^2+O(y^3).
\]
Divide by $\eps y^2$, let $y\downarrow0$ and then $\eps\downarrow0$.
Patterns on three or more proposals disappear in the first limit;
a two-proposal witness on the right costs $O(\eps^2 y^2)$ and
disappears in the second. A singleton cannot win against zero on
both sides. We are left with a right singleton and either a distinct
left singleton or a left two-proposal cycle \emph{using the right
proposal}. Both cases matter.

Name the right proposal first. There is no ordering divisor: on
two given proposals there is at most one such pattern. Indeed if
both singletons are feasible a cross-wiring would require both
sources on the common stem, forcing the two climbs to intersect.
For singleton pairs the slope signs fix the order. Counting distinct
two-point sets more than once costs $O(y^3)$ by the pattern bound.

Write $P,Q$ for right and left witness slopes. For two singletons
the cost volume is $\eps y^2 P_+(-Q)_+$. For a left two-proposal
cycle it is the area
\[
 0<z_1<\eps y P_+,\qquad
 0<z_2<\big(y(-Q)_+-z_1\big)_+ .
\]
Divided by $\eps y^2$ this tends to $P_+(-Q)_+$ and is bounded by
it, so the height estimate allows passage under the integral.
Write $\psi(a,b,c)=\E[P_+(-Q)_+]$ when the two lengths are $a,b$
and their overlap is $c$. By \eqref{eq:crtmetric} the centered
Gaussian pair has variances $2a,2b$ and covariance $2c$. Thus
$\psi$ is homogeneous of degree one and $\psi(a,b,0)=\sqrt{ab}/\pi$.

\smallskip\noindent\emph{Three ways to share length.}
Put $R_0=\rho^2\int_0^\infty L^2e^{-qL^2/2}\,dL=\sqrt{\pi/24}$.
Disjoint singletons contribute, by \eqref{eq:swclimbs},
\[
 \rho^2\int_{a,b>0} e^{-q(a+b)^2/2}
          \frac{\sqrt{ab}}{\pi}\,da\,db=R_0/8,
\]
since $\int_0^1\sqrt{r(1-r)}\,dr=\pi/8$. For the other cases let
$U,V$ be pendant lengths and $W$ the stem length in the two-tip
tree. Their density is $q^2 S e^{-qS^2/2}$ for $S=U+V+W$.
Measure stem positions from the fork toward the root. Change to
exclusive lengths $u,v$ and shared length $c$, so
$a=u+c,\ b=v+c,\ L=u+v+c$.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=1.02cm,y=.91cm,font=\footnotesize]
\foreach \dx in {0,6.5}{
 \begin{scope}[shift={(\dx,0)}]
 \draw[gray!65,line width=1pt] (-1.6,3.3)--(0,1.7)--(1.6,3.3)
                              (0,1.7)--(0,0);
 \node[above] at (-1.6,3.3) {tip 1};
 \node[above] at (1.6,3.3) {tip 2};
 \node[below] at (0,0) {root};
 \draw[teal,very thick] (-1.65,3.3)--(-.05,1.7)--(-.05,.94);
 \fill[ink] (0,.94) circle (1.9pt);
 \node[left] at (-.09,.94) {source 1};
 \end{scope}
}
\draw[clay,very thick,densely dashed] (1.65,3.3)--(.05,1.7)--(.05,.36);
\fill[ink] (0,.36) circle (1.9pt);
\node[right] at (.09,.36) {source 2};
\draw[clay,very thick,densely dashed] (8.15,3.3)--(6.55,1.7)--(6.55,.94)
 (4.95,3.3)--(5.80,2.45);
\fill[ink] (5.75,2.45) circle (1.9pt);
\node[left] at (5.63,2.4) {source 2};
\node at (0,-.87) {(a) Two singletons};
\node at (6.5,-.87) {(b) Singleton and two-proposal cycle};
\end{tikzpicture}
\caption{The two overlapping cases in the curvature calculation.
Read the climbs downwards. A proposal jumps from source $i$ to tip
$i$ (jumps not drawn). The solid path is the right singleton. The
dashed paths are the left witness: in (b) they go from tip 1 to
source 2 and from tip 2 to source 1. The two witnesses compete;
only climbs \emph{within} a witness have to be disjoint.}
\label{fig:fork}
\end{figure}

For overlapping singletons (Figure~\ref{fig:fork}a) both sources lie on the stem, at
$w_1,w_2$. If $w_1<w_2$, take $c=w_1$, $u=U$,
$v=V+w_2-w_1$. Integration over $W\ge w_2$ gives
$q e^{-qL^2/2}$, and the free difference $w_2-w_1$ ranges
from zero to $v$. The reverse order gives free length $u$.

For a right singleton and a left cross-wired cycle
(Figure~\ref{fig:fork}b), source one
must be reachable from both tips, hence lies on the stem at $w$.
The climb from tip one to source two must stop before the fork,
at distance $r$ from tip one. Now $a=U+w$, $b=r+V+w$ and
$c=r+w$. Take $u=U-r$, $v=V$. Integrating $W\ge w$ again gives
$q e^{-qL^2/2}$, and $r$ ranges from zero to $c$.

All these linear substitutions have unit absolute Jacobian.
The free lengths sum to $u+v+c=L$. Rescale by $L$ to the unit
simplex, gaining $L^2$ from volume and $L$ from $\psi$. Since
$q\int_0^\infty L^4 e^{-qL^2/2}\,dL=3R_0/\rho^2$, we obtain
\[
 \beta_2=R_0(1/8+3\mathcal I),\qquad
 \mathcal I=\int_{\substack{u,v>0\\u+v<1}}
 \psi(c+u,c+v,c)\,du\,dv,\quad c=1-u-v .
\]

\smallskip\noindent\emph{Evaluating the simplex integral.}
Take $u,v,c$ independent unit exponentials. The same radial
substitution gives $\E\psi(c+u,c+v,c)=6\mathcal I$ since
$\int_0^\infty L^3e^{-L}\,dL=6$. Represent $P=D+H$, $Q=E+H$
using conditionally independent centered normal increments of
variances $2u,2v,2c$, respectively for $D,E,H$. After mixing they
are independent with density $e^{-|z|}/2$, by the characteristic
function $\int_0^\infty e^{-(1+t^2)u}\,du=(1+t^2)^{-1}$.
Given $H=z\ge0$, the two positive-part means are
$z+e^{-z}/2$ and $e^{-z}/2$; their product is even by symmetry.
Hence
\[
 6\mathcal I=\int_0^\infty(z+e^{-z}/2)(e^{-z}/2)e^{-z}\,dz
 =1/8+1/12=5/24 .
\]
This gives $\beta_2/R_0=11/48$. To separate the two overlaps,
weight by $c$ for Figure~\ref{fig:fork}b. The radial factor becomes
$4!=24$ and the density of $H$ becomes $(1+|z|)e^{-|z|}/4$
(the characteristic function is $(1+t^2)^{-2}$). Thus inserting
$(1+z)/2$ in the last integral gives $\E[c\psi]=13/72$.
In units of $R_0/576$ the cycle contributes
$576\cdot3(13/72)/24=13$, the disjoint pair contributes $72$,
and the overlapping singletons give the remaining $47$.

In contrast, squaring
\eqref{eq:swalpha} and passing to polar coordinates gives
\[
 \frac{\alpha^2}{R_0}
 =\frac1{\pi\sqrt2}\int_0^{\pi/2}\sqrt{\sin 2\theta}\,d\theta
 \ge\frac{1+(1-\pi/4)/2}{\pi\sqrt2}>\frac{11}{48},
\]
using $\sqrt s\ge s[1+(1-s)/2]$ on $[0,1]$ by convexity of
$s^{-1/2}$, then $\pi<22/7$ and $\sqrt2<10/7$. For equal adjacent
intervals the joint probability is therefore $\beta_2 y^2+O(y^3)$,
strictly below the product $\alpha^2y^2+O(y^3)$ for small $y$.
\end{proof}

\section{Fixed noise and the origin of the coefficient}\label{sec:tree}

\begin{theorem}\label{thm:tree}
For each fixed $0<t\le1$ there is a deterministic $q(t)$ such that
\[
 d(\sigma_{t/n},\sigma)\longrightarrow q(t)
 \quad\text{in probability and in }L^1,\qquad
 \lim_{t\downarrow0}\frac{q(t)}{t^{2/3}}
 =\int_0^\infty H(z)(1-H(z))\,dz=c_{\rm G}.
\]
\end{theorem}

The limits here are ordered. We first put both matchings on the same
Poisson weighted infinite tree (PWIT), in the sense of \cite{Aldous}.
Then we identify the scale and law of the difference of the two tree
messages. The two messages do \emph{not} have the same law. Symmetry
of the scaled difference will follow only in the limit.

\subsection{The two recursions}
Use lengths $w=nY$ and noisy costs $c=w+tg$, where $g$ is the
corresponding entry of $G$. On the tree, independently at each vertex,
the child edges carry a rate-one Poisson process of lengths $w_i>0$
with independent standard normal marks $g_i$. Write $\phi,\Phi$ for
the normal density and distribution function. Consider the joint update
\begin{equation}\label{eq:tree-rde}
 x=\min_i(w_i-x_i),\qquad f=\min_i(w_i+tg_i-f_i),
\end{equation}
where the child pairs are independent copies of the output pair,
independent of the incident process. Write $L(v)=(1+e^{-v})^{-1}$
and $\mu(dv)=L(v)(1-L(v))\,dv$. The first coordinate will have law
$\mu$. This law is preserved by the first update, since
$\E(v+x)_+=\log(1+e^v)$ and the survival is the Poisson void probability.
For $t>0$ the second update applied to $\mu$ gives survival at zero
$\exp\{-\E(x-tg)_+\}<1/2$, by strict increase of the expectation
of the positive part under independent Gaussian smoothing.

\begin{lemma}\label{lem:tree-fields}
There are solutions of \eqref{eq:tree-rde} with uniformly exponential
tails for $0\le t\le1$. In their recursive construction each coordinate
is measurable from its own cost tree. As $t\downarrow0$,
$U=f-x$ tends to zero in every finite positive moment.
\end{lemma}
\begin{proof}
First clip the second output to $[-D,D]$, $D>0$. Laws with first
marginal $\mu$ and this second-coordinate bound form a compact convex
set in the weak topology. The update is continuous: to test minima
below a fixed level the expected number of relevant points with
$w>K$ tends uniformly to zero by the logistic and normal tails.
On the bounded interval the list is finite and one may include
the test level as a sentinel. Upper truncations can be removed by
comparison with the candidate at the shortest edge. Thus the
Schauder--Tychonoff theorem gives a fixed law.

With a fresh normal $g$ put $I(v)=\E(v+f-tg)_+$ and $a=I(0)$.
For $|v|<D$, $\PP(f>v)=e^{-I(v)}$. For $v>0$,
$I'(v)\ge\PP(f>0)/2=e^{-a}/2$ almost everywhere. Consequently
\[
 \E f_+\le\int_0^\infty \exp(-a-ve^{-a}/2)\,dv=2,
 \qquad a\le 2+\E|g|.
\]
This bounds the upper tail exponentially, uniformly in $D,t$;
$\PP(f<-v)\le I(-v)$ for $0<v<D$ gives the same lower-tail bound
by integration of the upper tail and Gaussian decay. Strict tails
beyond the clip vanish. We can now let $D\to\infty$ along a weakly
convergent subsequence: the same distant-point truncation works
uniformly by these bounds, and both unclipped minima are tight
(the lower tails by the expected candidate counts). This also proves
passage through the recursion as $t\downarrow0$. A limiting second
survival then satisfies
$S(v)=\exp\{-\int_{-v}^\infty S(y)\,dy\}$, whence
$S'(v)=-S(v)S(-v)$ and $S(v)+S(-v)=1$ by differentiation and
the boundary limits. Thus $S=1-L$.

We give the shared-innovation uniqueness test for each marginal
separately; compare the endogeny criterion of \cite{AB} and the
logistic case of \cite{Bandy}. The integral proof for logistic
messages appears in both \cite[\S9.1]{PaperI} and \cite[\S12.3]{DA}.
Here we need it also for signed costs. For the second marginal the cost
intensity is $\rho_t(c)\,dc$, with $\rho_t(c)=\Phi(c/t)$ for $t>0$;
use $\rho_0(c)=\mathbf 1_{\{c>0\}}$ for the original marginal.
Put $\mathcal K_t h(v)=\int_{\R}\rho_t(v+y)h(y)\,dy$.
For the corresponding survival and density,
\[
 S=e^{-\mathcal K_t S},\qquad p=-S'=S\mathcal K_t p.
\]
Indeed the void exponent integrates the survival over possible
costs, and its derivative is the probability that $v+f-tg>0$
(with the respective scalar input), giving the second identity.
In particular $0<p\le S$; the support is unbounded above since the
void exponent is finite at every level.

For two copies of this same marginal satisfying a joint fixed point
with identical incident costs, let
$\delta(v)=S(v)-\PP(f_1>v,f_2>v)$. The union of the two forbidden
candidate sets gives
\[
 \delta=S(1-e^{-\mathcal K_t\delta})\le S\mathcal K_t\delta.
\]
Multiply by $p/S$ and integrate. By symmetry of the kernel and
Tonelli the two integrals agree and are at most $\int p=1$.
Strict inequality wherever $\mathcal K_t\delta>0$ forces
$\delta=0$ almost everywhere, hence everywhere by continuity.
Thus the copies agree. This applies in particular to any joint
limit at zero noise. The moment conclusion follows by the tail bounds.

To construct the upward messages, start with independent fixed-law
pairs at depth $m$ and recurse toward the root. Consistency as $m$
increases gives the infinite process. For either scalar coordinate
the children can be ordered by its own costs: there are finitely many
below any level, and reordering leaves the descendant processes
independent and identically distributed, independent of the list.
Take two conditionally independent replicas given this scalar cost
tree. Conditional resampling factors over descendant trees, since the
branches including their upward fields are independent before
conditioning and independent of the incident list. The replicas
therefore satisfy the preceding bivariate test. Their equality makes
the conditional law a point mass. This holds at every descendant;
in particular the original fields are independent of the normal marks.
No uniqueness across different candidate noisy marginal laws is needed.
\end{proof}

\subsection{Optimality on the marked tree}
Give the root a fair bipartite color. Invariance means that the expected
sum of a nonnegative test over root incidences is unchanged on reversing
the distinguished edge and rerooting, with all marks carried along.
Compute outward messages recursively, omitting the receiving neighbor
in each minimum. Poisson insertion gives the incidence law:
$dw\,\phi(g)\,dg$ times two independent half-trees with opposite root
colors, with all other messages recovered from the two sides and the
joining edge. This proves invariance. Moreover each directed message
is almost surely the measurable function of the corresponding side
from Lemma~\ref{lem:tree-fields}, by this same incidence identity.
Thus these messages may be added to any invariant marking on the
observable tree without losing reversal. Root assertions of probability
one propagate to all vertices by reversal on bounded length cutoffs
and countable exhaustion.

Fix either scalar cost, denoted here by $c$. Each vertex $i$ chooses
the smallest incoming score $c_{ij}-m_{j\to i}$, where $m$ is the
corresponding message. The first two scores $a_i<b_i$ are distinct
and integrable: at the root the number through level $v$ is Poisson
with mean $I(v)$ for that marginal, exponentially small on the left
and growing at least linearly on the right. Selection is mutual since
the test is $c_{ij}<m_{i\to j}+m_{j\to i}$. Hence we have a perfect
matching. Use the two-score potential $\alpha_i=(a_i+b_i)/2$
as in \cite[\S9.3]{PaperI}; compare \cite[\S12.2, (44)]{DA}.
On selected edges
$c_{ij}=a_i+b_j=a_j+b_i$; on other edges
$c_{ij}\ge b_i+a_j,b_j+a_i$. Thus
\[
 c_{ij}\ge\alpha_i+\alpha_j,
\]
with equality precisely on selected and mutually second edges.
Reversal gives expected selected cost $2\E\alpha_{\rm root}$ and
the same lower bound for every invariant perfect matching. Even the
sum of all incident negative parts is integrable, since
$\int_0^\infty\E(w+tg)_-\,dw<\infty$.

For uniqueness we adapt the branch insertion of
\cite[Section~18]{PaperI};
here the scalar omitted-edge message alone must be preserved.
The equality graph has degrees one or two. For a one-ended infinite
path the root probabilities of being at distances $j$ and $j+1$
from its endpoint agree by reversal between these levels. All are
therefore zero, excluding such paths everywhere. Suppose the root
$i$ lies on a doubly infinite path with positive probability, and let
$j$ be its mutual second neighbor. Insert a new independent branch
at $i$ with incoming score strictly between $a_i$ and $b_i$.
The set of such insertions has positive intensity since the incoming
message has unbounded upper support and the edge cost has positive
density on positive intervals. By exhaustion some finite $K$ gives
positive probability of the event with a fresh length uniform on
$(0,K)$ and independent normal mark and subtree. Before imposing
the score test this insertion gives a law absolutely continuous
relative to the original one, with density the number of root lengths
through $K$ divided by $K$, by Poisson insertion with entire branches
as marks. Recompute outward messages. The message $i\to j$ is still
$a_i$, so all choices and second choices on the $j$ side persist,
but $j$ is no longer second at $i$. This makes $j$ the endpoint of
a one-ended infinite path, a contradiction. Thus the equality graph
consists of finite paths. Any invariant optimum must have zero slack
almost surely, and the perfect matching of each such path is unique.

\subsection{Transfer with signed costs}
Root the finite graph uniformly over both colors. At bounded original
length cutoff and depth, neighborhoods converge to the marked PWIT,
and empirical averages of bounded local tests converge in probability
to their tree means. Indeed the one- and two-root exploration couplings
of \cite[Lemma~8.2]{PaperI} allow identical independent normals on
coupled edges. Incident sums of bounded terms are allowed by the
uniform second moment of the cutoff degree.

For nonnegative single-edge tests the expected incident sum is bounded
by integration against $dw\,\phi(g)\,dg$, since $n$ times the length
density is $e^{-w/n}$. In particular the incident sums of $c_-$
and $(w/2+tg)_-$ have uniformly bounded second moments (integrate
both powers and use independence), and their expected tails beyond
$w>K$ vanish uniformly. The minimum average original cost has bounded second moment by
Atashbar's radial Gamma bound \cite[\S18, Proposition~18]{Atashbar};
see also \cite[Proposition~5.2]{PaperI}. Testing the original
matching on the noisy array adds an independent centered normal of
variance $t^2/n$ to that average.
Thus the positive part of the noisy minimum average is uniformly
integrable. Also $w/2\le c+(w/2+tg)_-$ bounds the expected original
partner length of the noisy optimum by a constant. For either matching
the partner escapes cutoff $K$ with probability $O(1/K)$.

We next bound the limsup of the expected minimum average by the tree
optimum, for either cost. Keep tree matching edges only if $w\le K$
and $|c|\le K$. The expected deficit and omitted absolute cost tend
to zero. At fixed $K$, approximate the retained indicator in incidence
$L^1$ by symmetric binary local tests retaining these cutoffs.
Indeed the incidence measure on $w\le K$ is finite; increasing bounded
neighborhoods generate the observable tree, so take conditional
expectations, symmetrize and threshold at $1/2$. We can use continuity
sets for the finite-neighborhood law by regularity, symmetrizing
by intersection with their reversals. Drop every edge touching a
vertex of load $l\ge2$. There $l\le2(l-1)$ and the excess load is
bounded by the incident error count. By reversal the expected number
of deleted incidences at the root is at most four times the expected
error count. Each error costs at most $K$. We thus have local partial
matchings of arbitrarily small expected deficit and average cost
arbitrarily close to the tree value, with the corresponding empirical
bounds in probability on finite graphs.

Complete a partial matching missing $un$ pairs using only new edges
with $g\le0$. The simultaneous expansion proof of
\cite[Lemma~8.1]{PaperI} applies with thresholds doubled:
at $2000\log(en/j)$ the independent cheap-edge probabilities after
thinning are at least $500\log(en/j)/n$ for large $n$, the lower
bound used there. Thus with probability tending to one, uniformly
over partial matchings, both the fraction of rows touched and the
sum per row of positive costs of newly inserted edges are at most
$C\int_0^u\log^2(e/v)\,dv$. There is no conditioning on the partial
matching. Comparing initial and final edges, loss from deleting
negative costs is at most $D$ times the touched fraction plus the
row average of incident sums of $c_-\mathbf 1_{\{c_->D\}}$.
The latter tends to zero in expectation uniformly as $D\to\infty$.
Choose $D$ first and then the deficit tolerance. On exceptional events
use uniform integrability of the positive part of the minimum.
This proves the asserted limsup.

Along any subsequence take a further joint rooted limit with both
binary matching marks. This uses tightness at each bounded depth
and cutoff, finitely many mark patterns at bounded size, and diagonal
exhaustion; length ties and cutoff boundaries are null. Reversal
passes by the degree second moment. The partner bounds give perfect
matchings at the root and hence everywhere. The expected signed cost
of each limit is at most the corresponding liminf along the extracted
subsequence: first bound the
positive cost and original length, pass negative parts using the
uniform moment and tail bounds, then increase cutoffs. The tree dual
and the limsup now force equality. Both limit markings are therefore
the unique optima on the \emph{same} marked tree.

Let $q(t)$ be their root disagreement probability. To see concentration,
use the local approximations above to predict the two finite partners,
counting missing predictions as errors. At fixed cutoffs joint local
convergence gives convergence of expected incident errors against the
actual marks, using the continuity sets above and degree truncation;
partners beyond the cutoff contribute $O(1/K)$. Thus the expected
error fraction can be made arbitrarily small. Empirical disagreement
of the predictions concentrates by the two-root calculation, and
Markov's inequality removes the prediction errors. The disagreement
fraction is identical on the two colors. This proves the first
assertion of Theorem~\ref{thm:tree}, including $L^1$ by boundedness.

\subsection{The scale of the message difference}
We adapt the close-second estimate and stationary averaging in
\cite[\S\S10.1--10.2]{PaperI}. Compare also D'Ambrosio's treatment
of an edge surcharge \cite[\S13, (53), Lemmas~18--19]{DA}.
The key change is visible after two updates: instead of a translation
of the threshold we get Gaussian smoothing. Its leading term is a
second derivative, not a first derivative.

By insertion with two independent copies of \eqref{eq:tree-rde}
and a fresh normal $g$,
\begin{equation}\label{eq:tree-disagreement}
 q(t)=\E\big[(f_1+f_2-tg-(x_1+x_2)_+)_+\big].
\end{equation}
Indeed this integrates the interval of positive lengths selected
by the new test but not the old. Write $R_t$ for the increase in
expected original partner length. By the old dual it equals the
expected old slack of the new edge. By the new dual, since the
old partner has mean mark zero,
\begin{equation}\label{eq:tree-slack}
 0\le R_t\le -t\E g_{\rm new}
 =t\int_0^\infty\E\phi((f_1+f_2-w)/t)\,dw\le t^2.
\end{equation}
The equality integrates the normal mark below the selection threshold.
Absolute integrability follows from finiteness of
$\E[|g|(f_1+f_2-tg)_+]$ and $\E[(f_1+f_2-tg)_+^2]$.

Initially take
\[
 b=\max(t^{2/3},\E U_+),\qquad A=U/b,\qquad \gamma=t/b.
\]
Both $b$ and $\gamma$ vanish. Call the old minimum $x$ the type.
Conditional on $x$, the winning child's type has kernel
\[
 K(x,dy)=\frac{\mathbf 1_{\{y>-x\}}\mu(dy)}{L(x)}.
\]
Independently, competitors of gap $r>0$ and type $y$ have Poisson
intensity $\mathbf 1_{\{y>-x-r\}}\mu(dy)\,dr$. These statements
follow by changing variables from lengths to old scores and taking
the first point. Conditional on their types, the children retain
their independent conditional increments, and the incident marks
are fresh normals. The kernel is reversible for
$\nu(dx)=2L(x)\mu(dx)$. Subscripts on probabilities or expectations
change only the distribution of the indicated parent type.

\begin{lemma}\label{lem:tree-tail}
For $128b\le s\le1$ and all sufficiently small $t$,
\begin{equation}\label{eq:tree-tail}
 \PP_\nu(U>2s)\le C t^2/s^3.
\end{equation}
The variables $A$ are uniformly integrable as $t\downarrow0$ under
both $\mu$ and $\nu$.
\end{lemma}
\begin{proof}
Insert an edge of length $w=x+y+r>0$, $r>0$, between independent
environments of types $x,y$. Write $D_x,D_y$ for the gaps between
their first and second old scores before insertion. The edge is
old-unselected and its slack after insertion is
\[
 r-\tfrac12\{\min(r,D_x)+\min(r,D_y)\}.
\]
Use $U_x>2s$, $s/2<r<s$, $g\le0$ and
$\max(1,1-x)\le y\le\max(1,1-x)+1$. We show that conditional on
such $y$, the event $D_y\le s/4,\ U_y\ge-s/4$ has probability at
least $cs$ for an absolute $c>0$.

For a generic child put $B=U_i-tg_i$, so $\E B_+\le2b$.
The winning child's probability of $B>s/4$ is at most
$8b/(sL(y))\le16b/s$. Among the competitors of gap $v$ forbid
$B>v+s/4$, of total intensity at most $\E(B-s/4)_+\le2b$.
Require a competitor with $0<v<s/4$ and $B\le s/4$, of intensity
at least $(s/4)(1/2-8b/s)$ since $L(y+v)\ge1/2$. These disjoint
Poisson tests and the winner test are independent given $y$.
Together they give a close second and keep every new score above
or at $y-s/4$, proving the claim.

The inserted edge is now selected since $r<U_x+U_y-tg$ and has
slack at least $s/8$. The indicated interval of $y$ has $\mu$-mass
at least $cL(x)$ by the logistic density. Integrating in $r$ and
over the marks yields
$c s^3\PP_\nu(U>2s)\le R_t$, proving \eqref{eq:tree-tail} by
\eqref{eq:tree-slack}.

For any event $E$ split at $L(x)=v$ to get
$\PP_\mu(E)\le v+\PP_\nu(E)/(2v)$. Since $t^2\le b^3$,
\[
 \PP_\mu(A>z)\le C z^{-3/2}\quad(256\le z\le2/b),\qquad
 \PP_\mu(U>2)=O(b^{3/2}).
\]
For $j=1,2$, H\"older's inequality and the uniform moments of $U$
give $\E_\mu[U_+^j;U>2]=O(b^{(3/2)(1-1/p)})=o(b)$ for $p>3$.
Integration up to $2/b$ and these bounds beyond it prove uniform
integrability of $A_+$ and $b\E_\mu A_+^2=o(1)$.

For the lower tail use the old winner and a union bound over competitors:
\[
 \PP_\mu(A<-z)\le\PP_{\mu K}(A-\gamma g>z)
       + b\E_\mu(A-\gamma g-z)_+,\qquad z>0.
\]
The density $d(\mu K)/d\mu=-\log(1-L(y))$ is in every finite
$L^p(\mu)$. Thus the upper tail of $A$ under $\mu K$ is
$O(z^{-9/8})$ on the same range by H\"older with power four.
Beyond it, the expectation of $A_+$ is $o(1)$: apply H\"older
to the density, $U_+$ and $\mathbf 1_{\{U>2\}}$ with exponents
$16,16,8/7$, then divide by $b$. Hence $(A-\gamma g)_+$ is
uniformly integrable under $\mu K$. The second term in the last
display integrates over $z>0$ to at most
$b(\E_\mu A_+^2+\gamma^2)=o(1)$. This controls the negative part
as well, and $d\nu/d\mu\le2$ transfers both conclusions.
\end{proof}

\subsection{Projection onto the stationary type law}
Take any subsequence along which $(x,A)$ converges weakly and
$t^2/b^3\to\theta\in[0,1]$; such extractions are possible by
Lemma~\ref{lem:tree-tail}. Put $h_t(x,z)=\PP(A>z\mid x)$.
Let $S_\gamma$ convolve in $z$ with a centered normal of standard
deviation $\gamma$, let $Rh(z)=h(-z)$, and put $P=KS_\gamma R$.
Relative to $x$ in units of $b$, the winner contributes
$\gamma g-A_i$ and each competitor contributes $r/b+\gamma g-A_i$.
Thus the conditional minimum has survival
\begin{equation}\label{eq:tree-winner}
 \begin{aligned}
 h_t&=T_t(1-P h_t),\qquad T_t=e^{-bJ_t},\\
 J_t(x,z)&=\int_0^\infty
 \PP_\mu(y>-x-bv,\ A-\gamma g>v-z)\,dv .
 \end{aligned}
\end{equation}
Here $y$ is the type paired with $A$. Gaussian smoothing removes
threshold ties, and $J_t\le |z|+1+\gamma\E|g|$.

Let $h(x,z)$ denote the conditional survival in the weak limit.
At each continuity level of the limiting marginal, $h_t(\cdot,z)$
converges against bounded continuous type tests, hence all $L^1(\mu)$
tests by density. This also holds along levels converging to that level
by squeezing. Applying it to the kernel density for each fixed $x$,
then integrating over the normal, gives $Ph_t(x,z)\to Kh(x,-z)$
for almost every $z$. Hence \eqref{eq:tree-winner} gives
$h=1-KRh$ almost everywhere and so $h=K^2h$. In coordinates
$u=L(x)$ the kernel samples uniformly from $[1-u,1]$. The first
sample exceeds $1/2$ with probability at least $1/2$, so $K^2$
dominates half of Lebesgue measure restricted to $[1/2,1]$.
This contracts essential oscillation by a factor at most $3/4$.
Thus the limiting increment is independent of type. For the rest of
this proof write $H$ for its survival function, still to be identified
with the profile in Section~\ref{sec:intro}. Then $H(-z)=1-H(z)$
almost everywhere. In particular
the limiting law is symmetric even if it has atoms.

Set $M(z)=\int_z^\infty H(v)\,dv$ on the whole line. Then
\[
 J_t(x,z)\longrightarrow L(x)M(-z).
\]
Indeed on a bounded integration interval the type boundary has zero
mass and only countably many levels can be atoms. Above $V$ the
discarded integral is bounded by $\E_\mu(A-\gamma g+z-V)_+$,
uniformly small by Lemma~\ref{lem:tree-tail}.

Put $E_t=(T_t-1)(1-Ph_t)$. Iterating
$h_t=1-Ph_t+E_t$ once gives
\begin{equation}\label{eq:tree-iterate}
 h_t-K^2 S_\gamma^2 h_t=E_t-P E_t .
\end{equation}
We have $E_t/b\to-L(x)M(-z)H(z)$ almost everywhere and
$|E_t|/b\le |z|+C$. Integrate \eqref{eq:tree-iterate} against
$\nu(dx)\psi(z)\,dz/b$ for smooth compactly supported $\psi$.
By stationarity the left test becomes
\[
 \frac{\psi-S_\gamma^2\psi}{b}\longrightarrow-\theta\psi''
 \quad\text{in }L^1(dz).
\]
Indeed the variance is $2\gamma^2$ and the integrated third-order
Taylor remainder after division is $O(\gamma^3/b)=o(1)$.
On the right the test against $E_t/b$ is $\psi-RS_\gamma\psi$,
converging to $\psi-R\psi$ in $L^1((1+|z|)\,dz)$ by translation
continuity and Gaussian moments. These bounds justify the limits
without differentiating the finite-noise tails. Since
$\int L\,d\nu=2/3$, we obtain in distributions
\begin{equation}\label{eq:tree-projection}
 \theta H''=\tfrac23\{H(z)M(-z)-(1-H(z))M(z)\}.
\end{equation}

If $\theta=0$, eventually $b=\E U_+$ and uniform integrability gives
$M(0)=1$. But \eqref{eq:tree-tail} at $s=bz/2$ implies bounded
positive support in the limit: for fixed $z>256$ the bound is
$O(t^2/(b^3z^3))$, and the limit under $\nu$ is the same by type
independence. Equation~\eqref{eq:tree-projection} would give
$H=M/(M+M(-z))\le M$ almost everywhere on $z\ge0$, since
$M(-z)\ge1$. Thus $M'\ge-M$, contradicting bounded support.
By subsequence contradiction $b=O(t^{2/3})$.

Repeat the extraction with $b=t^{2/3}$, redefining $A,\gamma$
accordingly. Uniform integrability persists by the bounded ratio,
the bound on $J_t$ remains linear with a changed constant, and now
$\theta=1$. The locally bounded right side of
\eqref{eq:tree-projection} gives $H$ a locally $C^1$ representative
by two integrations, then a $C^2$ one by the equation. Right continuity
identifies the survival everywhere. Thus $H(0)=1/2$ and
$M(-z)=z+M(z)$ for $z\ge0$. By \eqref{eq:tree-tail} and the bounded
scale ratio, $H(z)=O(z^{-3})$ for large $z$, so $zM(z)\to0$.
This last condition matters: integration of
\eqref{eq:tree-projection} gives
\[
 H'=k-\tfrac23 M(z)(z+M(z)).
\]
Since $H$ tends to zero and its derivative now tends to $k$, we
must have $k=0$. Hence $M$ satisfies \eqref{eq:front}, and
Lemma~\ref{lem:profile} removes the subsequence dependence.

Finally divide \eqref{eq:tree-disagreement} by $b=t^{2/3}$.
The integrand is bounded by the uniformly integrable
$(A_1+A_2-\gamma g)_+$. Off $x_1+x_2=0$ its limit is
$\mathbf 1_{\{x_1+x_2>0\}}(A_1+A_2)_+$, where the increments now
denote independent limiting copies. This follows first for bounded
increments and marks away from the type boundary, then by truncation
and the null boundary probability. Independence from type, symmetry
of the logistic sum and symmetry of the limiting increments yield
\[
 \lim_{t\downarrow0}q(t)/t^{2/3}
 =\tfrac12\E(A_1+A_2)_+
 =\tfrac14\E|A_1-A_2|
 =\int_0^\infty H(z)(1-H(z))\,dz .
\]
The last identity integrates the probability that a level separates
the two copies. This completes the proof of Theorem~\ref{thm:tree}.

\section{Transport of full assignments and their Gaussian gains}\label{sec:transport}
For $t=n\eta>0$ set
\[
 b=t^{2/3},\qquad h=1/b,\qquad H=n/h,\qquad L=n/h^2=H/h.
\]
The moving window is $h,L\to\infty$. In this and the next section
$H$ counts rows at the displacement scale, $L$ sets the scale for
collision counts and $\rho$ denotes an error tolerance.
Rescale cost and slope together, writing $k_\pi$ for the number
of jumps after alignment:
\[
 C_\pi^*=nhR_\pi,\qquad B_\pi^*=h^{-1/2}\langle G,\sigma-\pi\rangle,
 \qquad S_\pi(v)=(vB_\pi^*-C_\pi^*)/L .
\]
The set $\mathcal B_D=\{\pi:m_\pi\le DH,\ C_\pi^*\le DL\}$
bounds both distance and cost.
Since $nh\eta=h^{-1/2}$ and $nh t^2=L$, we have
$\max_\pi S_\pi(v)=M_{v\eta}/t^2$ and $m_\pi/H=d_\pi/b$.
Importantly, $\mathcal B_D$ has no jump cutoff.

\begin{lemma}\label{lem:bounded}
For $n\ge70$, $h,L\ge1$ and $x\ge200$, except with probability
$Ce^{-cxL}$, every permutation scoring nonnegatively anywhere on
$[1/2,2]$ belongs to $\mathcal B_x$ and satisfies
$0\le B_\pi^*\le xL$, $k_\pi\le xL$.
\end{lemma}
\begin{proof}
Such a permutation has $2B_\pi^*\ge C_\pi^*\ge0$.
Given the costs and chart, $B_\pi^*$ has variance $2m_\pi/h$.
By Lemma~\ref{lem:laplace}, the expected sum of
$\exp(2B_\pi^*-C_\pi^*)$ at $m_\pi=m\ge2$ is at most
$(500/h)\exp(5m/h-2m^2/(9n))$. Summing above $xH$ using the
tangent to the exponent at $xH$ gives $O(e^{-cxL})$.
Likewise, completing the square gives
\begin{align*}
 \E\sum_\pi e^{2B_\pi^*-C_\pi^*/2}
 &\le 1+5000\sqrt L\,e^{81L/2},\\
 \E\sum_\pi e^{2B_\pi^*-C_\pi^*+k_\pi}
 &\le 1+2500\mathrm e\sqrt L\,e^{9(4+\mathrm e)^2L/8}.
\end{align*}
On these candidates the first exponent dominates both
$C_\pi^*/2$ and $B_\pi^*$, the second dominates $k_\pi$. Apply Markov's
inequality.
\end{proof}

We compare two sizes with the same \emph{real} $L$, using the sampled
graphs of \cite[\S\S11.3--11.4]{PaperI}. Comparing optimal values on
those graphs would not suffice: we need to transport the moved sets
of full assignments, before seeing the noise.

\subsection{The ideal record}
In the chart of
\cite[\S11.1]{PaperI}, a full assignment is a packing of nondiagonal
cycles. Write $c^*_{ij}$ for the edge costs summing to $C_\pi^*$.
Tree steps are free; a jump pays the first point of an independent
rate $1/(nh)$ Poisson process plus a nonnegative shift vanishing on
eligible pairs. Include dummy processes. We use the map representation of
\cite[Propositions~3.9--3.10]{PaperI}: conditional on $U$,
independently in each row generate the diagonal, its eligible prefix
and an image $f(i)$ uniform in that prefix given the diagonal.
These three variables form a row packet. The tree and $f$ agree off
the cyclic points of $f$, and neither has an edge out of that set.
Indeed the prefix-preserving R\'enyi--Joyal correspondence
concatenates the cycles into a path from an auxiliary mark to the
root, leaving the hanging trees untouched; compare
\cite[\S2.2]{Heilman}. No independence of tree rows is assumed.

Follow $f$ until a label repeats, then restart at a fresh label.
A bin represents $\lfloor\tau h\rfloor$ successive rows in this
exploration. A cut records a repeat and the restart it forces; a link
records a cheap jump. If two explorations have nearly the same record,
we can match the occupied pieces and give them the same Gaussian
increments even when the numbers of rows differ.

Fix a large $K$ and then a small $\tau>0$. Use three waves indexed by
$i=0,1,2$, with
\[
 (\alpha_0,\alpha_1,\alpha_2)=(K^6,100K,10^4/K^4),\qquad
 \lfloor\alpha_i L/\tau\rfloor\text{ bins in wave }i.
\]
Number bins globally in order. Give each bin three consecutive sites,
with free chronological arrows within each wave. Independently in each
bin $a$, choose a cut to bin $j<a$ with probability
$4\tau^2/(3L)$ for each such $j$, or no cut with the remaining
probability. A cut replaces the middle outgoing arrow by one to the
middle of $j$; the third site becomes a restart. Wave starts are also
restarts.

For $i=0,1$ independently given the cuts, take the first
$R_i^\circ=\lfloor2K\alpha_i L\rfloor$ restarts in wave $i+1$,
padding with nulls. Select a uniform subset of
$\lfloor K\alpha_i L\rfloor$ slots. At each selected real slot draw
independently a uniform sending bin in wave $i$, a uniform cost in
$[0,K]$ and permission of probability $2/3$. If permitted, add a
link from the sending middle site to that restart at the drawn cost.

The purpose of the three sites is to distinguish the pieces before
and after one exceptional position in a bin. Most bins will need
no such distinction. We retain the actual lengths of the pieces
when moving between matrices.

The record $\mathcal I$ lists cuts $(a,j)$ and kept links
(sending bin, receiving restart, exact cost). Name a restart by its
generating \emph{bin} or wave start, not its rank. Distance is the
cardinality of the symmetric difference of these typed records:
deleting a cut never renumbers later links. With discrete combinatorial
data and the usual topology on costs the space is a finite disjoint
union of compact cubes; distance is lower semicontinuous since equality
of two given costs is closed.

\subsection{Comparing two sizes}
\begin{lemma}\label{lem:transport}
Fix $D\ge1$ and $0<\rho<1$. For suitable $K,\tau$ and $\omega>0$,
and all sufficiently large $h,L$, one can couple the costs and chart
to the above record, without Gaussian noise. On this joint space
of costs, chart and record there is an event
$\mathcal A=\mathcal A(D,\rho,K,\tau)\subseteq\mathcal U_n$ with
\begin{equation}\label{eq:transportbad}
 \PP(\mathcal A^c\cap\mathcal U_n)
 \le C_{D,\rho}(L^{-1/2}+h^{-1/2}),
\end{equation}
where $\mathcal U_n$ is the common event on the chart variable $U$
of \cite[\S\S11.1--11.2]{PaperI}, including the exponential moment
bound in the proof of its Lemma~11.2. Its probability is $1-o(1)$
for all scales together.

For \emph{any two} good structures at the same $L$ with records at
distance at most $\omega L$, one can couple fresh Gaussian arrays,
each with its full product law given the pair of structures. With
conditional probability at least $1-Ce^{-cL}$, simultaneously in both
directions, every $\pi\in\mathcal B_D$ has a counterpart
$\pi'\in\mathcal B'_{D+1}$ with
\begin{equation}\label{eq:transport}
 \left|\frac{m_\pi}{H}-\frac{m'_{\pi'}}{H'}\right|\le\rho,
 \qquad (C^*)'_{\pi'}\le C_\pi^*+\rho L,
 \qquad S'_{\pi'}(1)\ge S_\pi(1)-\rho .
\end{equation}
\end{lemma}

\begin{proof}
The proof has four steps. First, a dual bound converts a few open
paths back to cycles while nearly preserving their occupied rows.
Second, we match two sampled graphs by their common record. Third,
we move path families through that graph, losing little occupied
length. Only in the last step do we draw Gaussian noise. The order
is essential: we have a count bound for full assignments, not for
the intermediate paths.

Call exceptions satisfying the bound in \eqref{eq:transportbad} small;
some estimates are unconditional, not uniform given $U$. We impose all
the good conditions below jointly.

\smallskip\noindent\emph{Full candidates and open families.}
Outside an exponentially small exception, all permutations of cost
at most $(D+1)L$ have at most $JL$ jumps and number at most
$e^{C_D L}$, for fixed $J\ge D+1$ and $C_D$. Indeed
Lemma~\ref{lem:laplace} gives
\[
 \E\sum_\pi e^{k_\pi-C_\pi^*}
 \le 1+2500\mathrm e\sqrt L\,e^{9\mathrm e^2 L/8}.
\]
Fix $0<\delta<1/10$ to be chosen in terms of these constants and $\rho$.

An open family consists of vertex-disjoint cycles and simple paths of
true nondiagonal edges; paths may be singletons. We first show that,
outside a small exception, every such family with occupied set $P$,
cost $C$, at most $JH$
sites, at most $JL$ jumps, $C\le JL$ and at most $\xi L$ paths has
a full replacement with moved set $M_\pi$ satisfying
\begin{equation}\label{eq:replace-support}
 |M_\pi\triangle P|\le\delta H,\qquad C_\pi^*\le C+\delta L
\end{equation}
for some fixed $0<\xi\le1$.

Choose $T>(J+1)/\delta$ and put $r_i=T$ on $P$, $-T$ elsewhere.
Maximize moved reward $\sum_{i\in M_\pi}r_i/h$ minus cost over
full assignments. Assignment duality with zero diagonal weights gives
$y_i\ge0$ summing to this optimum, at most $TJL$, and potentials
satisfying
\[
 y_i\ge r_i/h-c^*_{ij}+u_j-u_i\quad(i\ne j).
\]
A second optimal dual, for constant reward $(T+2)/h$, has mass
$O_T(L)$ outside an exponentially small exception: sum
$(500/h)\exp((T+3)m/h-2m^2/(9n))$ from a sufficiently large
multiple of $H$, by Lemma~\ref{lem:laplace}, to exclude larger
nonnegative candidates.

The second dual and the average of the two satisfy the unit-reward
inequalities of \cite[Lemma~11.2]{PaperI}. Removing jumps and cyclic
vertices leaves at most $(J+1)L$ noncyclic map stretches, since cyclic
vertices form suffixes of tree stretches. Apply that simultaneous
endpoint band lemma to both duals, with a budget covering both masses
and the stretch count. Subtracting the second potential from twice
the average puts $u$ in an interval of fixed width $W$ on all but
$3sH$ occupied sites, allowing $sH$ for each band and $sH$ cyclic
sites by \cite[\S11.1]{PaperI}. This works even for the reward
chosen from $P$. Trim each path to its first and last band sites,
dropping paths with none; keep cycles intact. Summing the inequalities
loses at most $W+T/h$ per remaining path by telescoping and the
missing last reward. Omitted costs are nonnegative. At a full maximizer,
comparison with this lower bound gives
\[
 C_\pi^*+(T/h)|M_\pi\triangle P|
 \le C+3sTL+\xi L(W+T/h).
\]
Take $s$ small and then $\xi$ small to prove \eqref{eq:replace-support}.

\smallskip\noindent\emph{The structural coupling.}
We need counts of edits, not the conclusion about optimal values.
We collect the inputs from
\cite[\S11.3, pp.~50--51, and proof of Lemma~11.5, pp.~53--56]{PaperI}.
Starting uniformly, in each actual bin query $\lfloor\tau h\rfloor$
distinct rows, following $f$ and restarting at repeats and wave
boundaries. Each restart draws uniform labels until one is unused.
Every draw consumes an attempt slot, even a failed draw of an already
used label. Keep nonloop map arrows except at wave ends. Outgoing
processes stay hidden until the sending wave is complete.
For $i=0,1$ uniformly inject wave $i$'s raw proposals through $K$ into the first
$R_i^\circ$ restart \emph{attempts} of the next wave, using a uniform
subset of proposals if necessary. A proposal is a paid link only if
its own attempt was used and successful and the destination lies in
the source prefix. No slots slide on rejection. Equivalently run the
waves first with independent uniform attempt streams, then draw the
Poisson counts, allocations and attributes, reading destinations from
the assigned slots. Indeed the stream filled with proposal destinations
and fresh labels is i.i.d.\ uniform for every allocation; the count
mean is $K/h$ times the deterministic sending size. Complete unused
draws independently as in \cite[\S11.3]{PaperI}.

\smallskip\noindent\emph{Imported bounds.}
Fix $z>0$. The following bounds hold jointly outside a small
exception in the sense of \eqref{eq:transportbad}, with fixed
auxiliary parameters. The probability includes the histories.
First, at most $zL$ allocations
through $K$ are missed in the sending waves (including skips), at most $zL$ affordable ineligible jumps
originate in the sample, and at most $zL$ raw proposals through $K$
originate on cyclic rows of the whole map. Here affordable means true
cost at most $K$. The last wave has at most $2K\alpha_2L$ proposals
through $K$, and there are at most $zH$ cyclic rows. These are the
bounds of \cite[\S11.1 and \S11.3, Counts of links and exceptional
edits]{PaperI}; in particular the ineligible estimate counts all raw
points in threshold strips, not just jumps selected by a witness.

Second, let $a_i$ and $b_i$ be the actual and ideal first repeat
laws at bin entry, given both pasts through the first label but
not its packet. Along the exploration,
$\sum_i\|a_i-b_i\|_{\rm TV}\le C_K\tau L+zL$.
Third, with the allocation below, the numbers of unmatched links
and of occurrences in multiply hit bins are each
$O_K(\tau+z)L+O(1)$. These are the contact, allocation and
location bounds in the proof of \cite[Lemma~11.5]{PaperI}.
They do not condition the draws on successful coupling.

\smallskip\noindent\emph{Conversion to edits.}
Here is how the two conditional estimates of
\cite[\S11.4, proof of Lemma~11.5]{PaperI} apply.
\begin{enumerate}[leftmargin=*]
\item At bin entry, given both pasts including the first label but
not its packet, maximally couple the first repeat category (earlier
bin, internal, none) to the ideal cut. Draw the actual path through
that image conditionally on its category, then share a fresh uniform
mark at a matched restart, using the unused-label quantile for the
actual success. Retain failures separately, with the geometric count
and uniform used labels. Give unmatched ideal restarts fresh marks.
The ideal cut and mark law is constant given the past. For the
actual within-bin estimates one must first sum the conditional path
kernel over the paired outcomes: this restores the actual category
weights and hence the fresh-row exploration, not a trajectory
conditioned on agreement. The first conditional estimate and its
conversion to edits, equation~$(*)$ on p.~54, bound mismatches including
extra repeats by $O_K(\tau+z)L+O(1)$ outside a small exception.
\item Given both histories and counts, pair the slot prefixes first
by matched restart names, completing arbitrarily including skips and
nulls. Each list deletion affects at most two prefix memberships.
Only now draw independent continuous priorities per pair, shared
within pairs, and take the two required prefixes in priority order.
Both allocation laws are uniform for every history. The count
discrepancy costs at most $zL$ per wave outside a small exception.
At matched selected successes share the source bin and exact cost.
Couple a uniform actual source position there to a fresh prefix
fraction of density $2x$ on $[0,1]$ by matching prefix classes,
independently per proposal even in repeated bins. The second
conditional estimate bounds all link discrepancies including
eligibility by $O_K(\tau+z)L+O(1)$ outside a small exception.
Indeed the actual rank fraction differs from the restart mark by
$O_K(1/h+1/n)$; the near-threshold bound uses the continuous density
\emph{before} conditioning on class agreement.

Given both histories, ideal priorities and source attributes have
their prescribed product law. Integrate out the actual history first:
the ideal marks are then independent uniforms given the unmarked cuts
and fresh ideal draws. At a fixed mark $v$ permission has probability
$1-v^2$, not $2/3$. Integrating the distinct marks, one per tested
slot, gives joint permission probability $(2/3)^r$ on any $r$ such
slots. This proves the required marginal law.
\end{enumerate}

By the locations estimate in the same proof, discard multiply incident
and boundary contacts and links to forced wave starts within the same
order of edits. Count cut sources, cut targets and proposal sources;
a restart just after a cut belongs to that cut. Delete a cut by
restoring the chronological arrow when present in the sequence (also
for an omitted self-loop), dropping the possible link to its restart.
No link deletion requires another cut deletion. Thus for two good
structures take the intersection of the surviving ideal occurrences,
also discarding links whose generating cuts do not survive in common.
At record distance at most $\omega L$ this costs on each actual graph
at most
\begin{equation}\label{eq:graph-edits}
 C_K(\tau+z+\omega)L+O(1)
\end{equation}
edge insertions and deletions in total. The resulting graphs have
identical bin incidences, with at most one interior special position
per touched bin. There are $O_K(L)$ touched bins by the repeat bound
of \cite[\S11.1]{PaperI} and the proposal counts. No joint law of
the two actual histories is needed.

\smallskip\noindent\emph{Moving a witness.}
Use one common interval $[0,\tau)$ per bin, disjoint across bins.
Place consecutive actual rows in successive subintervals of length
$1/h$, leaving the remainder empty; similarly use $1/h'$ on the
other side. Give nonsampled rows private disjoint intervals, distinct
also across sizes. Write $A_\pi$ for the union for moved rows, of
length $m_\pi/h$, and represent occupied sites similarly.

Take $\pi\in\mathcal B_D$. Cutting at its jumps and removing cyclic
suffixes gives at most $JL$ disjoint noncyclic map paths.
By \cite[Lemma~11.1]{PaperI}, choosing coverage tolerances $a,e$
with $aJ+e<\delta/2$ and the first wave large enough, these paths have at
most $\delta H/2$ sites outside the sample. In the original cycles
cut jumps above $K$, affordable jumps from cyclic rows, exceptional
affordable jumps from the sample (including last-wave ones) and up to
three interrupted noncyclic tree steps. For retained sampled jumps
use the first proposal. Restrict to sampled noncyclic sites, losing
at most $\delta H$ sites including cyclic ones for $z<\delta/2$.
This restriction cannot split a path or break a cycle meeting those
sites: from them a retained edge stays there or enters the cyclic
set, which has no remaining exit. Thus we have at most
\[
 (D/K+3z+2K\alpha_2)L+3
\]
paths, at most $JL$ paid links and bill at most $C_\pi^*$.

Cut used edges removed by \eqref{eq:graph-edits}, retaining all sites.
Each cut adds at most one path. Split each touched bin into the
nonempty pieces before, at and after its special position; leave
untouched bins whole. Inside a piece each adjacency is free and is
the only outgoing edge of its tail and only incoming edge of its head.
Hence fill each partly occupied piece and use all internal adjacencies
of occupied pieces: this extends or joins paths, possibly closing a
cycle, without adding paths or paid links. Every partly occupied piece
contained a path endpoint, so the added length is at most $2p\tau$
for $p$ paths before filling.

Contract occupied pieces and expand on the other side with the same
external choices, including identical link costs. The symmetric
difference in length is at most $O_K(\tau L)$ on touched bins and
$O_{K,\tau}(L)(1/h+1/h')$ elsewhere by rounding. Undo the target
edits by cutting used restored arrows missing in the actual graph,
again charging \eqref{eq:graph-edits}. Cut paid departures from cyclic
rows (at most $zL$) and discard cyclic sites (length at most $zL$).
No remaining edge leaves them. All remaining edges are true, of cost
at most billed since a later proposal or a tree link can overpay.

After fixing $\xi$, choose $K$ large for coverage and
$D/K+2K\alpha_2<\xi/4$. Then take $\tau,z,\omega$ small so all path
losses total below $\xi L$ eventually, $z<\delta/2$, and filling and
expansion together cost less than $2\delta L$ in length. Thus the
target family has at most $(D+1)H'$ sites, at most $JL$ jumps and
cost at most $DL$. Applying \eqref{eq:replace-support} there gives
\begin{equation}\label{eq:support-transport}
 |A_\pi\triangle A'_{\pi'}|\le5\delta L,\qquad
 (C^*)'_{\pi'}\le C_\pi^*+\delta L.
\end{equation}
The construction works in reverse on the same events. The finitely
many structural exclusions above give \eqref{eq:transportbad}.

\smallskip\noindent\emph{Fresh Gaussians.}
On the common refinement of the intervals take independent centered
normals of variance equal to length, writing $N(A)$ for their sum on
$A$. For row interval $I_i$ put $Z_i=\sqrt h\,N(I_i)$ and use private
independent standard normals $V_i$. In aligned coordinates set
\[
 G_{ii}=(V_i+Z_i)/\sqrt2,\qquad
 G_{i,\mathrm{parent}(i)}=(V_i-Z_i)/\sqrt2 .
\]
Use a dummy second coordinate at the root and fill all other entries
independently. Share only $N$ across sizes. Each array has independent
standard normal entries even given both structures, also after undoing
alignment.

For fixed $\pi$, $B_\pi^*-\sqrt2 N(A_\pi)$ is the sum over jump rows
of the parent comparator minus the chosen off-diagonal normal, divided
by $\sqrt h$, of variance $2k_\pi/h$. Thus for every pair satisfying
the support bound in \eqref{eq:support-transport} and both jump bounds,
the three-term square inequality gives
\[
 \Var(B_\pi^*-(B^*)'_{\pi'})\le6L(5\delta+J/h+J/h').
\]
Union bound over the Cartesian product of the two full cost-bounded
sets, not over open families. The chance that any such pair differs
in gain by more than $\rho L/2$ is at most
\[
 2\exp\left\{\left(2C_D-
 \frac{\rho^2}{48(5\delta+J/h+J/h')}\right)L\right\}\le2e^{-cL}
\]
for $\delta$ sufficiently small, then $h,h'$ sufficiently large.
With $5\delta<\rho/2$, \eqref{eq:support-transport} now implies
\eqref{eq:transport}, even for witnesses selected after observing
the noise.
\end{proof}

\section{Uniformity in the shrinking window}\label{sec:window}

The comparison in Lemma~\ref{lem:transport} controls scores, not
optimizers. We first show that a fixed accuracy in score suffices to
locate the displacement at a reference size. We will need this fact
only with probability tending to one, at no prescribed rate.

\subsection{A diameter bound by quantile extrapolation}

For an array $A$ put $R_A(\pi)=\langle A,\pi\rangle-C(A)$ and
write $W=Y+\eta G$.
\begin{lemma}\label{lem:diameter}
For every $e>0$ there is $\gamma>0$ such that, as $h,L\to\infty$,
with probability tending to one,
\[
 R_W(\pi),R_W(\pi')\le\gamma t^2
 \quad\Longrightarrow\quad d(\pi,\pi')<eb
 \qquad\text{for all }\pi,\pi'.
\]
\end{lemma}

\begin{proof}
Before aligning any rows or columns, write $W=\psi(V)$ entrywise by
increasing quantiles, with $V$ an array of independent unit exponentials.
Set $a=\eta^2/2$ and $D(v)=v+a-\psi(v)$. For a scalar entry, the survival
probability at $w$ is $\E\min(1,\exp(\eta G-w))\le\exp(a-w)$;
the density is at most this survival probability by conditioning on $G$.
Thus $D\ge0$ and $\psi'\ge1$, so $D$ is nonincreasing. With $D=D(V)$
in scalar expectations,
\begin{equation}\label{eq:discount}
 \E D=a,\qquad \E D^2=O(\eta^3),\qquad 2\E[VD]=\E D^2-a^2 .
\end{equation}
The first and last relations follow by matching the first two moments
of $W=V+a-D$. For the middle one, $\Pr(W\le0)\le\eta/\sqrt{2\pi}$,
so $\psi^{-1}(0)=O(\eta)$ for $\eta\le1$. On $W\ge0$ monotonicity
gives $D\le C\eta$, hence a contribution at most $C\eta\E D$.
On $W<0$ use $D\le C\eta+W_-$ and
$\E W_-^2\le\eta^3\E(G_-)^3/3$ by integrating against the exponential
density bounded by one.

Extrapolate past $W$ after dropping the common shift. For $j=0,1,2$ put
$A_j=V-jD(V)$, $C_j=C(A_j)$, and let $B_j=\langle D(V),\pi_j\rangle$
for an optimizer $\pi_j$ of $A_j$. Concavity and testing both endpoint
optimizers at the midpoint give
\[
 0\le\Gamma:=2C_1-C_0-C_2\le B_2-B_0,\qquad
 R_V(\pi)+R_{A_2}(\pi)=2R_W(\pi)+\Gamma .
\]
We need $\Gamma=o_{\Pr}(t^2)$. The total expected discount on the
array is $n^2a=t^2/2$, so $\E R_V(\pi_2)\le2\E B_2\le t^2$.
By the expected-quota bound of \cite[Theorem~4.1]{PaperI},
$\E d(\pi_2,\pi_0)\le 34^{2/3}t^{2/3}$.

For $j=0,2$ let $T_j$ be the inclusion threshold for entry $(1,1)$
in $A_j$ and $Q_j(x)=\Pr(nT_j>x)$. The threshold is independent of
$V_{11}$. Given the other rows it is a minimum of $n-1$ translates of
the other first-row entries, whose densities are at most one since
$v\mapsto v-jD(v)$ expands distances. A union bound makes $Q_j$
$1$-Lipschitz. Thus for $0<z\le1$,
\begin{align*}
 \Pr(V_{1,\pi_j(1)}\le z/n)
 &=n\int_0^{z/n}e^{-v}Q_j(n(v-jD(v)))\,dv\\
 &=n(1-e^{-z/n})Q_j(0)+O(z^2+t^2).
\end{align*}
Indeed the discount term in the error is at most $2n^2\E D$.
By row symmetry the two left sides differ by $O(b)$, so taking
$z=\sqrt b$ gives $|Q_2(0)-Q_0(0)|=O(\sqrt b)$. Now
\[
 \E B_j=n^2\E[D Q_j(n(V-jD))]=(t^2/2)Q_j(0)+O(t^3),
\]
since the error is bounded by $n^3\E[DV+2D^2]$ by Lipschitz continuity
(with $D$ here the scalar random variable). By \eqref{eq:discount}
this proves $\E\Gamma=o(t^2)$.

Finally $(eb/2)\sqrt n\to\infty$, so \cite[Theorem~4.1]{PaperI}
applied to $V$ gives, with high probability, $R_V(\pi)\ge
(e/2)^3t^2/100$ whenever $d(\pi,\pi_0)\ge eb/2$.
Choose $3\gamma<(e/2)^3/100$. On this event and $\Gamma\le\gamma t^2$,
every indicated near optimizer lies within $eb/2$ of $\pi_0$.
\end{proof}

\subsection{Reference sizes and concentration of records}

For each real $L$ tending to infinity we construct a reference system
(denoted by primes) with exactly this $L$ and
$m'_{\sigma'_{\eta'}}/H'\to c_{\rm G}$ in probability.
For each positive integer $j$ set $\bar t_j=j^{-3/2}$.
By Theorem~\ref{thm:tree} choose strictly increasing integers $N_j$
such that at every size $m\ge N_j$ and noise $\bar t_j/m$,
\[
 \Pr\bigl(\big|j d_{\sigma_{\bar t_j/m}}-j q(\bar t_j)\big|>1/j\bigr)<1/j .
\]
Take the largest $j$ with $N_j\le L$, and put
\[
 n'=\lceil Lj^2\rceil,\qquad h'=\sqrt{n'/L},\qquad
 t'=(h')^{-3/2},\qquad \eta'=t'/n'.
\]
At size $n'$ the displacement multiplied by $j$ at noise $\bar t_j/n'$
therefore tends to $c_{\rm G}$ by the iterated limit.
The multiplier $t'/\bar t_j$ tends to one. At the old scale
($h=j$, $n'/j^2\to\infty$), Lemma~\ref{lem:bounded} bounds the slopes
of both winning score lines by $200$ with high probability. Testing
each at the other point puts every new winner within
$400|t'/\bar t_j-1|$ of the old maximum in old score units.
Lemma~\ref{lem:diameter} at that scale and $h'/j\to1$ prove the claim.

\begin{lemma}\label{lem:records}
For fixed record parameters and fixed $p,\omega>0$, if a compact set
$\mathcal D$ of ideal records has probability at least $p$, then
\[
 \Pr\{\operatorname{dist}_{\rm edit}(\mathcal I,\mathcal D)>\omega L\}
 =O_{K,\tau,p,\omega}(L^{-1}).
\]
\end{lemma}
\begin{proof}
The distance $F$ is lower semicontinuous by compactness and lower
semicontinuity of edit distance, and changes by at most one per edit.
Given the cuts, generate the fixed-size slot subsets by independent
uniform priorities, and attach independent sending bins, costs and
permissions to the slots. Changing one priority swaps at most two slots
across the threshold; changing one attribute replaces at most one link.
The bounded differences variance inequality \cite[Chapter~3]{BLM} over $O_K(L)$ variables
gives conditional variance $O_K(L)$.

Changing one cut variable inserts or removes at most one restart name,
or leaves the list unchanged. The prescribed prefix, padded with
distinct null names, thus changes by at most a bounded number of names.
Pair the common names and complete to a bijection, sharing priorities
and attributes along the pairing. Only the changed cut and links on
unmatched names can differ. Hence the conditional mean has bounded
differences over the $O_{K,\tau}(L)$ independent cut variables.
Total variance gives $\Var F=O_{K,\tau}(L)$. Since
$p(\E F)^2\le\Var F$, the result follows by the second moment bound.
\end{proof}

\subsection{From positive probability to a conditional gap}

\begin{proof}[Proof of Theorem~\ref{thm:window}]
Fix $0<e<1/10$, take $0<\gamma<e$ as in Lemma~\ref{lem:diameter},
and set $D=200$, $0<\rho<\gamma/16$. Use Lemma~\ref{lem:transport}
at budget $D+1$ and accuracy $\rho$. In the reference system, with
probability tending to one the structural event $\mathcal A'$ holds,
a winner belongs to $\mathcal B'_D$, the maximum $V'=M_{\eta'}'/(t')^2$
lies in $[0,D]$, and
\begin{equation}\label{eq:referencegap}
 S'_{\pi'}(1)\ge V'-\gamma
 \quad\Longrightarrow\quad |m'_{\pi'}/H'-c_{\rm G}|\le2e
 \qquad\text{for every }\pi'.
\end{equation}
Indeed use \eqref{eq:transportbad}, Lemma~\ref{lem:bounded}, and the
reference convergence just proved with Lemma~\ref{lem:diameter}.

Cover $[0,D]$ by finitely many closed intervals of length at most $e$.
For each sufficiently large real $L$, for some deterministic member $I_L$
all preceding tests hold together with $V'\in I_L$ with
probability at least a fixed $p_0>0$. Thus with probability at least
$p_0/2$ a reference structure (all data except the Gaussian array)
is good and gives conditional probability at least $p_0/2$ to the
remaining tests including $V'\in I_L$.
There is a compact set $\mathcal D_L$ of ideal records of probability
at least $p_0/4$, each admitting such a structure. Indeed keep the
record as a separate coordinate in the joint structural experiment.
The variables can be realized in a product of Polish spaces, using
sequences for point lists. The tests, including consistency of the
coordinates, are Borel; the conditional test integrates a Borel
indicator against the fresh Gaussian law. Take a compact subset of the
successful structural event by inner regularity and project it onto the
record coordinate.

Fix a good target structure whose record is within $\omega L$ of
$\mathcal D_L$, with $\omega$ from Lemma~\ref{lem:transport}.
Fix any qualifying reference structure at a nearest record.
Under the Gaussian coupling the reference tests and \eqref{eq:transport}
hold together with probability at least $p_0/2-C\exp(-cL)\ge p_0/3$.
Consider on the target
\[
 A=\max_{\pi\in\mathcal B_{D+1}} S_\pi(1),\qquad
 B=\max_{\substack{\pi\in\mathcal B_{D+1}\\ |m_\pi/H-c_{\rm G}|>3e}}
 S_\pi(1),
\]
omitting all gap tests if the second set is empty.
On the intersection,
\[
 |A-V'|\le\rho,\qquad B\le V'-\gamma+\rho .
\]
Indeed the reference winner transfers into $\mathcal B_{D+1}$ since
both normalized size and cost increase by at most $\rho$. Conversely
all target witnesses transfer to full reference assignments, and
those contributing to $B$ still violate the distance conclusion of
\eqref{eq:referencegap}. It matters here that \eqref{eq:referencegap}
has no budget restriction.

Consequently in the target Gaussian marginal alone,
$\operatorname{dist}(A,I_L)\le\rho$ and $A-B\ge\gamma-2\rho$
together have probability at least $p_0/3$. Both maxima are
$\sqrt{2(D+1)/L}$-Lipschitz in the target standard normals:
each linear part has squared norm $2m_\pi/(hL^2)$.
The gap has at most twice this Lipschitz constant.
By Gaussian concentration \cite[Chapter~5]{BLM}, a function of Lipschitz constant $r$
deviates from its mean by more than $u$ with probability at most
$2\exp(-u^2/(2r^2))$. Thus for large $L$ the conditional mean of
$A$ lies within $2\rho$ of $I_L$ and that of the gap is at least
$\gamma-3\rho$, or the positive probability just obtained would be
impossible. Applying concentration once more gives
\begin{equation}\label{eq:targetgap}
 \operatorname{dist}(A,I_L)\le3\rho,\qquad A-B\ge\gamma/2
\end{equation}
except with conditional probability $C_e\exp(-c_eL)$ or less.
This argument is pointwise in the target structure; no measurable
choice of reference depending on the target is needed.

Let $E_h$ be failure of \eqref{eq:targetgap} or of the bounds
$m_\pi\le DH$, $C_\pi^*\le DL$, $0\le B_\pi^*\le DL$ for any candidate
nonnegative somewhere on $[1/2,2]$. These bounds involve no jump count.
By Lemma~\ref{lem:bounded} and Markov's inequality, the latter failure
has conditional probability at most $C\exp(-cL/2)$ outside a set of
matrices of probability at most $C\exp(-cL/2)$. Therefore
\begin{equation}\label{eq:windowexception}
 \Pr_{Y,U}\{\mathcal U_n,\ \Pr_G(E_h\mid Y)>C_e\exp(-c_e L)\}
 \le C'_e(L^{-1/2}+h^{-1/2}).
\end{equation}
Indeed $E_h$ depends only on $Y,G$. Outside the Markov exception,
any realization good in \eqref{eq:transportbad} and close to
$\mathcal D_L$ certifies the conditional bound for that matrix.
Apply Lemma~\ref{lem:records} and \eqref{eq:transportbad} to the
complement. We have not assumed the chart to be determined by $Y$.

On $E_h^c$, $A=M_\eta/t^2$. To locate $I_L$, use the reference sizes
themselves as targets in \eqref{eq:windowexception}. Then
$\operatorname{dist}(V',I_L)\le3\rho$ with high probability.
Lemma~\ref{lem:bounded} gives uniform integrability, while
Proposition~\ref{prop:energy} gives $\E V'\to1/4$. By convexity of
distance to an interval, $\operatorname{dist}(1/4,I_L)\le3\rho+o(1)$
as real $L\to\infty$. Thus eventually $|M_\eta/t^2-1/4|\le2e$
on $E_h^c$, by the width of $I_L$.

\medskip
\noindent\emph{Interpolation and original cost.}
Use grid points $\eta_-(1+\lambda)^j\le\eta_+$, $j\ge0$, with
$0<\lambda<\min(e,\gamma/(8D))$. At a successful grid point $\eta$,
every winner at $v\eta$, $1\le v\le1+\lambda$, lies in $\mathcal B_D$
and scores at least $A-2D\lambda$ at multiplier one, by testing the
two winners and using their slope bounds. Hence \eqref{eq:targetgap}
forces $|m_\pi/H-c_{\rm G}|\le3e$ for each such winner. Also
$|M_{v\eta}-M_\eta|\le D\lambda t^2$. Multiplying the old normalized
displacement by $v^{-2/3}$ and the old normalized gain at $v\eta$ by
$v^{-2}$ gives errors $O(e)$ throughout each step, including ties.

Put $L_{\min}=n(n\eta_-)^{4/3}$ and $h_{\min}=(n\eta_+)^{-2/3}$.
In \eqref{eq:windowexception} the marginal law of $(Y,U)$ and event
$\mathcal U_n$ are common to all scales. Summing the two geometric
series from opposite ends bounds the probability of exceptional
matrices by
\[
 \Pr(\mathcal U_n^c)+C_{e,\lambda}
 (L_{\min}^{-1/2}+h_{\min}^{-1/2})=o(1).
\]
On the other matrices the conditional failure probabilities for the
same $G$ sum to at most $C_{e,\lambda}\exp(-c_e L_{\min})$ since $L$
increases geometrically. No joint coupling of the ideal records at
different scales is required.

Apply the gain conclusion on $[\eta_-/2,2\eta_+]$. For each original
$\eta$ set $F(v)=M_{v\eta}/t^2$. We can thus require
$\sup_{1/2\le v\le2}|F(v)-v^2/4|\le\delta$ simultaneously, for any
fixed $\delta>0$. Each winner $\pi$ at $1$ supplies a supporting
slope $s=B_\pi^*/L$ of $F$. The secants to $1\pm a$, $0<a<1/2$, give
\[
 |s-1/2|\le a/4+2\delta/a,\qquad R_\pi/t^2=s-F(1).
\]
Choose $a$ small and then $\delta$ sufficiently small for the given
tolerance. Enlargement changes $L_{\min}$ by only a constant factor,
so the conditional failure bound is at most $\exp(-c L_{\min})$
eventually, with $c>0$ depending on the tolerance.

Finally, use Lemma~\ref{lem:bounded} alone on a ratio-two grid.
At cutoff $x$ it bounds all three normalized quantities by $2x$
throughout each successful step, for every winner. The joint probability
that any step fails is at most
\[
 C\sum_{j\ge0}\exp(-c x L_{\min}2^{4j/3})
\]
for all large $x$. This yields uniform integrability of every fixed
power of the supremum, hence the asserted $L^p$ convergence.
Measurability follows since the active set of each of finitely many
affine score lines is a closed interval, possibly empty or a singleton,
with endpoints determined by finitely many linear inequalities.
\end{proof}

\section{Where the two limits meet}\label{sec:connection}

At a fixed critical amplitude there is positive probability that no
row changes. Nevertheless the large-amplitude behavior of that same
random path recovers all three deterministic equivalents.

\begin{corollary}\label{cor:join}
For one realization of the marked CRT,
\[
 \sup_{|y|\ge A}
 \left\{\left|\frac{X(y)}{|y|^{2/3}}-c_{\rm G}\right|
 +\left|\frac{Z(y)}{y^2}-\frac14\right|
 +\left|\frac{F(y)}{y^2}-\frac14\right|\right\}
 \longrightarrow0
\]
almost surely and in $L^p$ for every fixed $1\le p<\infty$ as
$A\to\infty$.
\end{corollary}
\begin{proof}
Consider the positive half-line. If convergence of the $p$th moment
fails, choose $A_j\to\infty$ and deterministic $B_j\ge A_j$ finite
so that the moments over $[A_j,B_j]$ stay bounded away from zero,
by monotone convergence. For each fixed $j$ the corresponding
finite-matrix moments converge to these moments by
Theorem~\ref{thm:critical}. Indeed, a time change uniformly close to
the identity changes the continuous normalizing factors by $o(1)$
on this fixed compact interval, and all powers of the suprema are
uniformly integrable. Choose increasing $n_j$ so large that the
moment errors are at most $1/j$ and $B_j/n_j^{3/4}\le1/j$.
At $\eta=yn_j^{-7/4}$ we have
\[
 \frac{X_{n_j}(y)}{y^{2/3}}=\frac{d_{\sigma_\eta}}{t^{2/3}},
 \qquad
 \frac{Z_{n_j}(y)}{y^2}=\frac{R_{\sigma_\eta}}{t^2},
 \qquad
 \frac{F_{n_j}(y)}{y^2}=\frac{M_\eta}{t^2}.
\]
Theorem~\ref{thm:window} on this subsequence contradicts the lower
bound. Use $-G$ on the other side (both optimizers are covered at
ties). The tail suprema are nonincreasing, so convergence in
probability also gives almost sure convergence.
\end{proof}

The roles of the two trees are quite different. The continuum tree
describes the joint competition of finitely many relevant alternatives
on each bounded interval. The infinite tree identifies a local
disagreement probability. Their agreement here uses a finite-matrix
comparison; neither tree has been substituted for the other.
A natural question is which parts survive for a different error
distribution. A central limit theorem for a fixed long cycle alone
would not control the best among all the cycles.

\appendix
\section{The diffusion profile and the decimal}\label{sec:front}

\begin{lemma}\label{lem:profile}
There is exactly one nonnegative solution of \eqref{eq:front}.
It is positive and strictly decreasing, and both $M$ and $-M'$
decay at least exponentially.
\end{lemma}
\begin{proof}
Shoot from $M(0)=a>0$ with slope $-1/2$. Until exit from
$M>0$, $M'<0$, the solution is convex, so it cannot blow up.
The first exit is through either $M=0$ or $M'=0$, never both by
initial-value uniqueness. Each exit is transverse and hence open
in $a$. Small initial values exit through zero height, by continuous
dependence at $a=0$. For $a=2$ the slope reaches zero by time one:
otherwise $M\ge3/2$ up to that time, forcing $M''\ge3/2$.
Connectedness gives a global nonexiting solution. Its increasing
derivative tends to zero by nonnegativity, and its limiting height
must vanish by the equation.

Conversely every nonnegative decaying solution stays in this region
by convexity and uniqueness. The difference of any two satisfies
$w''=\tfrac23(z+M_1+M_2)w$ and $w'(0)=0$; if $w(0)>0$ then
$w\ge w(0)$ forever, contradicting decay. For $z\ge1$, comparison
with $M(1)\exp[-\sqrt{2/3}(z-1)]$ bounds $M$ from above: a positive
interior maximum of the difference is impossible. Use
$-M'(z)\le M(z-1)$ for the derivative.
\end{proof}

\subsection*{Classical normalization}
Let $r=3^{-1/3}$ and $x=rz$. Set $Y_*(x)=r(z+2M(z))$ on the positive
half-line and extend evenly. Direct substitution gives
\[
 Y_*''=Y_*^2-x^2,\qquad Y_*'(0)=0,\qquad
 Y_*(x)-|x|\longrightarrow0\quad(|x|\to\infty).
\]
This is the diffusion flame problem in
\cite[p.~25, (38)]{Linan}; compare the symmetric specialization of
\cite[(1)--(7)]{Rasmussen}. Equivalently, if $s=(2/3)^{1/3}$,
$A(x)=sM(x/s)$ and $B(x)=A(x)+x$ for $x\ge0$, then
$A''=B''=AB$. Extend by $A(-x)=B(x)$; this is the
unit-flux reaction front of \cite[\S4]{Koza}.
An extra integration constant in the first integral of
\eqref{eq:tree-projection} would change the flame equation.
It was the probabilistic tail bound that removed it.

The classical action also gives a check on the normalization. Write
\[
 I=\int_{\R}\left\{
 \tfrac12(Y_*'^2-1)+Y_*^3/3-x^2Y_*+2|x|^3/3
 \right\}dx=T+U,
\]
where $T$ is the integral of the derivative term including its
subtraction. The dilation $\lambda Y_*(x/\lambda)$ changes the
action to $\lambda T+\lambda^4U$. The equation and exponential
decay make the first variation zero, including the boundary terms.
Thus $T+4U=0$. Since $1-Y_*'^2=4H(1-H)$ on the positive side,
$I=-3r c_{\rm G}$. This conversion concerns the value at the
solution; no minimization over signed functions is required.

\subsection*{An integer enclosure}
Here are details of the finite calculation for \eqref{eq:constant}.
They bound only the deterministic integral. The reduction of the
random problem to this integral is proved in Section~\ref{sec:tree}.

Set $V=M'$, $Q(z)=\int_0^z V^2$ and use steps $1/D$ up to $T_0=15$,
with $D=32$. At a step starting at $s=j/D$ write $m_i,v_i,q_i$ for
ordinary power-series coefficients of $M,V,Q$ in $z-s$. With
$m_{-1}=0$ and $*$ denoting convolution, use
\[
 (i+1)(m_{i+1},v_{i+1},q_{i+1})
 =\big(v_i,\tfrac23(sm_i+m_{i-1}+(m*m)_i),(v*v)_i\big).
\]
At each step check $|m_0|,|v_0|\le1$. By induction
$|m_i|\le4^i$, $|v_i|\le4^{i+1}$:
the bound on $|v_{i+1}|/4^i$ is
$2(15+1/4+i+1)/(3(i+1))\le16$.
Also $|q_{i+1}|\le16\cdot4^i$. The convergent series solve the
initial-value problem throughout the step. Evaluate through degree
44 by Horner's rule, widening each result by
$4\sum_{i>44}(4/D)^i$ on each side. Check $s+m_0>4/(D-4)$
to ensure $z+M(z)>0$ throughout the step, using the bound on
the variation of $M$.

All interval endpoints are multiples of $10^{-55}$. Use the
least and greatest of the four endpoint products for each
multiplication in a convolution, summing before rounding, and
round divisions outwards by floor and negated floor. Start with
$V(0)=-1/2,\ Q(0)=0$ and set
\[
 a=6242746018880268427050082815\cdot10^{-28},
 \qquad b=a+5\cdot10^{-28}.
\]
The three runs of \texttt{enclose.py} in the accompanying calculation
give the following outward bounds.
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Initial height & Quantity & Enclosure\\
\midrule
$a$ & $M(15)$ & $[-1883455,-1883454]\cdot10^{-22}$\\
$b$ & $V(15)$ & $[129330943,129330944]\cdot10^{-22}$\\
$[a,b]$ & $\int_{15}^\infty H^2$ for the solution & $[0,10^{-26}]$\\
\bottomrule
\end{tabular}
\end{center}
After a zero-height exit the solution remains negative and decreasing
as long as $z+M>0$; after a zero-slope exit it remains positive
and increasing. The terminal signs therefore certify opposite exits,
bracketing the solution by Lemma~\ref{lem:profile} and the shooting
argument. For that solution the last row uses
$\int_{15}^\infty H^2\le H(15)M(15)$. Subtracting $Q(15)$ and
this tail from $M(0)$ in the interval run gives
\eqref{eq:constant}.

\section*{Computation and AI assistance}
The companion archive \texttt{gaussian-calculation.zip} contains the
integer calculation in Appendix~\ref{sec:front}. Run
\texttt{python -B enclose.py} with Python~3; no external packages
are needed. The six output lines are listed in \texttt{CERTIFICATE.md}.
No simulation enters a proof.

The author directed this research. Large language models contributed substantially to the
mathematical exploration, proof proposals, computation, writing and
adversarial review. The manuscript has not undergone independent
human peer review.

\end{document}